\documentclass[a4paper,11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=1.08in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Sph}{\mathbb S^2}
\newcommand{\epure}{\varepsilon_{\mathrm{pure}}}
\newcommand{\emix}{\varepsilon_{\mathrm{mix}}}

\newcommand{\Prob}{\operatorname{Prob}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\Proj}{\mathcal P}
\newcommand{\FS}{\mathrm{FS}}
\newcommand{\Tr}{\operatorname{Tr}}

\hypersetup{
 pdftitle={Quantitative rigidity from barycentric closure},
 pdfauthor={J\'er\^ome Nicolas}
}

\title{Quantitative rigidity from barycentric closure}
\author{J\'er\^ome Nicolas\\[3pt]
\small Lyc\'ee Saint-Charles\\
\small 5 rue Guy Fabre, 13232 Marseille Cedex 01, France\\
\small \texttt{jerome.nicolas@ac-aix-marseille.fr}\\
\small ORCID: \href{https://orcid.org/0009-0000-8574-8103}{0009-0000-8574-8103}}
\date{}

\begin{document}

\maketitle

\begin{abstract}
We quantify how preparation independence constrains pure-state dynamics
under branchwise evolution with fixed probabilities. The mixed defect
$\emix$ is half the largest discrepancy between averaged velocities at
equal barycentres, and the pure defect $\epure$ is the uniform distance
from a single von Neumann generator. These defects are comparable for
continuous tangent fields on the pure states of $\mathbb C^d$. For
Hamiltonian fields, $\emix\le\epure\le A_d\emix$, with
$A_d=2d^d/(d+1)^{d-1}$ for every norm on traceless Hermitian matrices.
The canonical affine residual has a unique universal scalar
signed-measure representation with total-variation cost $A_d$.
A common unitary evolution controls all preparations at finite times.
We classify exactly closed dynamics under multiplicative reweighting
and exactly closed Hamiltonian reductions from a preserved norm shell.
Qubit examples illustrate both ensemble rules and the shell scale.
\end{abstract}

\noindent\textbf{Keywords:} barycentric closure, nonlinear quantum dynamics, quantitative rigidity, geometric quantum mechanics, affine approximation.\par
\smallskip
\noindent\textbf{MSC2020:} Primary 81P16. Secondary 81P15, 53D20, 41A50, 41A44.
\medskip

\section{Introduction}
Two preparation procedures can produce the same density matrix while
using different ensembles of pure states. Ordinary unitary evolution
preserves this equivalence. For a nonlinear pure-state dynamics, one
may ask a quantitative version of the same question: if different
preparations have almost the same averaged velocity, must the underlying
field be close to a single unitary generator?

To ask this question one must specify how a pure-state evolution acts on
an ensemble. We first use the \emph{branchwise rule}: each branch follows
the prescribed field, and its probability remains fixed. The evolved
density matrix is the average of these evolved branches. A field is
\emph{barycentrically closed} if any two ensembles with the same density
matrix have the same averaged velocity. This is a property of the field
and of convex decompositions. The branchwise rule gives it a dynamical
interpretation.

Let $\Herm_d$ be the real space of Hermitian $d\times d$ matrices,
$\Herm_d^0$ its traceless subspace, and $\Proj_d$ the manifold of
rank-one orthogonal projectors on $\mathbb C^d$, where $d\ge2$.
A continuous pure-state field is a map $B$ with $B(P)\in T_P\Proj_d$.
For a norm $\mathsf N$ on $\Herm_d^0$, we compare two quantities. The
\emph{mixed defect} $\emix^{\mathsf N}(B)$ is half the largest
discrepancy between averaged velocities of ensembles with equal
barycentres. The \emph{pure defect} $\epure^{\mathsf N}(B)$ is the
uniform distance from the fields $P\mapsto-i[h,P]$, with one fixed
traceless Hermitian matrix $h$. Their precise definitions appear in
Section~\ref{sec:general-defects}. Commutator contributions cancel
between equal barycentres, giving
$\emix^{\mathsf N}\le\epure^{\mathsf N}$. The substantive question
is the converse estimate.

\paragraph{Quantitative results.}
The proof separates affine reconstruction from the geometry of pure
states. We select a canonical affine part by orthogonal projection with
respect to the unitary-invariant probability measure. The canonical
residual is the field left after subtracting this affine part.
An affine field is automatically independent of the preparation, but
need not be tangent to $\Proj_d$. For an arbitrary continuous tangent
field, a finite-dimensional correction restores this tangency. For a
Hamiltonian field the correction is unnecessary: its affine projection
is already a commutator. This distinction gives the following results.
\begin{enumerate}
\item For every continuous tangent field and every fixed norm,
Theorem~\ref{thm:general-continuous-stability} proves
$\epure^{\mathsf N}\le C^{\rm gen}_{d,\mathsf N}\emix^{\mathsf N}$,
with $C^{\rm gen}_{d,\mathsf N}<\infty$.
In particular, exact closure characterises von Neumann fields without
a Hamiltonian assumption.
\item For fields Hamiltonian with respect to the Fubini--Study
symplectic form, Theorem~\ref{thm:general-dimensional-stability} gives
\begin{equation}
 \emix^{\mathsf N}(B)\le\epure^{\mathsf N}(B)
 \le A_d\emix^{\mathsf N}(B),\qquad
 A_d=\frac{2d^d}{(d+1)^{d-1}}.
 \label{eq:intro-general-bound}
\end{equation}
The same coefficient works for every norm and every Hamiltonian
potential. The defects and the best approximating generator may depend
on both.
\item Lemma~\ref{lem:general-reconstruction-norm} computes the exact
norm $A_d$ of the canonical affine residual operator.
Proposition~\ref{prop:universal-reconstruction-general} also shows that
its scalar signed-measure representation, universal over Hamiltonian
fields, is unique. Its total-variation cost therefore cannot be reduced
within this reconstruction class. This does not assert optimality of
$A_d$ as a rigidity constant.
\item Proposition~\ref{prop:finite-time-trace} controls every
preparation by one common unitary evolution. Proposition
\ref{prop:finite-support-general-d} bounds the number of pure states
needed to realise the mixed defect. These statements connect uniform
field approximation with finite-time comparisons and finite ensembles.
\end{enumerate}

For example, suppose the field $B$ is $C^1$, so its flow is unique.
Let $\|\cdot\|_1$ be the trace norm, put
$\delta=\emix^{\|\cdot\|_1}(B)$, and choose a best trace-norm
generator $h$. Write $W_t=e^{-iht}$ and
$d_{\rm tr}(\rho,\sigma)=\tfrac12\|\rho-\sigma\|_1$.
If $B$ is Hamiltonian, every branchwise evolved ensemble $\nu$, with
initial density matrix $\rho_0$ and evolved density matrix $\rho_\nu(t)$, satisfies
\begin{equation}
 d_{\rm tr}\bigl(\rho_\nu(t),W_t\rho_0W_t^\dagger\bigr)
 \le\tfrac12 A_d\delta t\qquad(t\ge0).
 \label{eq:intro-finite-time}
\end{equation}
Two preparations of $\rho_0$ consequently remain within trace distance
$\min\{1,A_d\delta t\}$. At later times they need not have equal
barycentres, so the initial mixed-defect condition cannot simply be
reapplied. What persists is the common unitary comparison. The defect
has units of inverse time, and for $\delta>0$ the estimate guarantees
a small error when $t\ll1/(A_d\delta)$.

\paragraph{Physical setting and earlier classifications.}
The Hamiltonian hypothesis and the fixed-weight rule are separate
assumptions. Kibble and Weinberg formulate nonlinear quantum dynamics
through Hamiltonian functions on projective space that need not be
expectations of fixed operators
\cite{Kibble1979,Weinberg1989,BrodyHughston}. In this setting the
effective Hamiltonian matrix can depend on the pure state.
Section~\ref{subsec:Hamiltonian-fields} gives its explicit commutator
form and an example. Fixed weights specify how the field acts on
statistical preparations. For classical Hamiltonian transport they
describe the pushforward of a probability measure, but that observation
alone does not fix a nonlinear extension of quantum dynamics.

The Hughston--Jozsa--Wootters (HJW) theorem supplies a preparation interpretation:
every finite decomposition of a density matrix can be selected by a
measurement on a purifying ancillary system~\cite{HJW}. With trace
distance as the distinguishability measure,
Proposition~\ref{prop:remote-preparation} identifies the mixed defect
with the largest initial separation rate of two such preparations. Under the
branchwise rule, spacelike-separated preparation choices and readouts
give the ensemble-signalling mechanism discussed by Gisin
\cite{Gisin1990}. HJW supplies the preparations, not their nonlinear
evolution rule. This qualification is essential in the preparation and
no-signalling literature
\cite{SimonBuzekGisin,BonaComment,SimonBuzekGisinReply,
SvetlichnyCritique,CavalcantiMenicucciPienaar,FedidaKent}.
Section~\ref{sec:general-defects} states the operational assumptions
and distinguishes this initial rate from an information capacity.

The exact zero-defect statements fit a classical geometric framework.
Affine automorphisms of the state space and automorphisms of the
positive cone are classified by unitary or antiunitary transformations
and by congruences, possibly composed with transposition, respectively
\cite{Kadison1965,Schneider1965,HeHouLi}. Our infinitesimal statements
start with a pure-state field and averaged velocities, without assuming
a mixed-state flow in advance. Their role is to identify the comparison
class. The principal contribution is the quantitative estimate.

\paragraph{Changing the mixture rule and deriving the pure-state field.}
Brody, Gustavsson and Hughston argue that mixed-state dynamics need not
be deduced from pure-state dynamics by fixed-weight averaging
\cite{BrodyGustavssonHughston}. The covariance equation of Brody and
Graefe provides a concrete alternative~\cite{BrodyGraefe2012}.
Its branches evolve nonlinearly while their probabilities change, and
the two effects cancel the preparation dependence.
Theorem~\ref{thm:exact-weighted-closure} characterises the continuous
pure-state fields and multiplicative weight rates with this exact
closure property. They generate normalised congruence flows, giving an
infinitesimal counterpart of the segment-preserving classification in
Ref.~\cite{HeHouLi}. This classification clarifies why changing the
ensemble rule changes the exact comparison dynamics.

A complementary question is how a projective Hamiltonian field arises
from an ambient classical model. Motivated by Schwarz's programme of
recovering quantum dynamics near classical equilibrium~\cite{Schwarz2025},
Section~\ref{sec:shell} treats a smooth Hamiltonian preserving a single
norm shell $S_c=\{z\in\mathbb C^d:|z|^2=c\}$, with $c>0$.
Its restriction induces a projective field. Corollary
\ref{cor:exact-shell-closure} proves that exact barycentric closure is
equivalent to a quadratic restriction
$H|_{S_c}=z^\dagger hz+\gamma$, with $h$ Hermitian and $\gamma$ real.
This application identifies the information retained by a quadratic
moment observer and the limitations of that interpretation.

Section~\ref{sec:qubit-framework} concludes with explicit qubit examples.
Remark~\ref{rem:shell-Bloch-dictionary} translates the shell scale into
Bloch coordinates, and Proposition~\ref{prop:maximally-mixed-fibre}
identifies optimal preparations for even fields at the maximally mixed
state. The covariance field illustrates fixed-weight preparation dependence
and its cancellation by reweighting. Quadratic potentials and the
cross-Kerr model give equal pure and mixed defects. These computations
make the normalisations concrete without entering the separate extremal
problem for the best qubit constant. That problem is studied in the
companion manuscript~\cite{NicolasQubit}. All results proved here are
independent of that study. Section~\ref{sec:open} discusses the remaining
quantitative questions.

\section{Barycentric defects and remote preparation}
\label{sec:general-defects}

We first formulate the comparison without choosing coordinates or an
ambient classical model.  Fix an integer $d\ge2$.  Let
$M_d(\mathbb C)$ be the space of complex $d\times d$ matrices, let
$A^\dagger$ denote the Hermitian transpose of $A$, and let $I_d$ be the
$d\times d$ identity matrix. We write $\Tr A$ for the trace and
$[A,C]:=AC-CA$ for the commutator. Define
\[
 \Herm_d:=\{A\in M_d(\mathbb C):A^\dagger=A\},
 \qquad
 \Herm_d^0:=\{A\in\Herm_d:\Tr A=0\},
\]
viewed as real vector spaces.  The pure states and density matrices are
\[
 \Proj_d:=\{P\in\Herm_d:P^2=P,\ \Tr P=1\}
 \simeq\mathbb {CP}^{d-1},
 \qquad
 \mathcal D_d:=\conv\Proj_d.
\]
Thus $\Proj_d$ is the manifold of rank-one orthogonal projectors and
$\mathcal D_d$ is the compact convex set of positive semidefinite matrices
of trace one.  The tangent space of $\Proj_d$ at $P$ is
\begin{equation}
 T_P\Proj_d=\{-i[A,P]:A\in\Herm_d\}\subset\Herm_d^0.
 \label{eq:projective-tangent-space}
\end{equation}
A \emph{pure-state field} is a continuous map
$B:\Proj_d\to\Herm_d^0$ with $B(P)\in T_P\Proj_d$ for every $P$.

For $h\in\Herm_d^0$, define the infinitesimal von Neumann field
\begin{equation}
 U_h(P):=-i[h,P],
 \qquad P\in\Proj_d,
 \label{eq:unitary-field-general-d}
\end{equation}
and let $\mathscr U_d:=\{U_h:h\in\Herm_d^0\}$.  Removing the scalar
part makes $h\mapsto U_h$ injective. We use units $\hbar=1$ in the
quantum interpretation. Let $\mathsf N$ be any norm on
$\Herm_d^0$ and write
\[
 \|B\|_{\infty,\mathsf N}
 :=\max_{P\in\Proj_d}\mathsf N(B(P)).
\]
For a compact space $\mathcal Y$, let $\Prob(\mathcal Y)$ denote its Borel probability
measures. The barycentre of $\nu\in\Prob(\Proj_d)$ is the density
matrix
\begin{equation}
 K_\nu:=\int_{\Proj_d}P\,d\nu(P)\in\mathcal D_d.
 \label{eq:general-barycentre}
\end{equation}

\begin{definition}[Pure and mixed defects]
\label{def:general-defects}
For a continuous pure-state field $B$ on $\Proj_d$, define
\begin{align}
 \epure^{\mathsf N}(B)
 &:=\inf_{h\in\Herm_d^0}\|B-U_h\|_{\infty,\mathsf N},
 \label{eq:general-pure-defect}\\
 \emix^{\mathsf N}(B)
 &:=\frac12
   \sup_{\substack{\nu,\eta\in\Prob(\Proj_d)\\K_\nu=K_\eta}}
   \mathsf N\!\left(\int_{\Proj_d}B\,d\nu-
                     \int_{\Proj_d}B\,d\eta\right).
 \label{eq:general-mixed-defect}
\end{align}
\end{definition}

The pure defect is the uniform error of the best single von Neumann
generator.  The mixed defect is half the largest ambiguity in the average
velocity of two ensembles representing the same density matrix. We call
$B$ \emph{barycentrically closed} when these averages agree for every
pair with the same barycentre, equivalently when $\emix^{\mathsf N}(B)=0$.
This condition is independent of the norm. The formulas also define the
two defects for any continuous map $B:\Proj_d\to\Herm_d^0$.
Tangency becomes essential when we identify the comparison class in
Section~\ref{sec:projective-rigidity}. Since $U_h$ is the restriction of
a linear map of $P$, equal-barycentre
ensembles have the same $U_h$-average.  Hence
\begin{equation}
 \emix^{\mathsf N}(B)\le\epure^{\mathsf N}(B).
 \label{eq:general-easy-comparison}
\end{equation}

\subsection{Measure duality}

The factor $1/2$ in \eqref{eq:general-mixed-defect} makes the natural
signed-measure ball have total variation one.  Let
\[
 \mathcal A_d
 :=\{P\mapsto\Tr(YP):Y\in\Herm_d\}
 \subset C(\Proj_d;\mathbb R)
\]
be the $d^2$-dimensional space of affine observables restricted to pure
states. Scalar matrices supply its constants.  For a finite signed Borel
measure $\mu$, let $\|\mu\|_{\TV}:=|\mu|(\Proj_d)$ and set
\begin{equation}
 \mathcal M_{0,d}
 :=\left\{\mu:\|\mu\|_{\TV}\le1,\quad
          \int_{\Proj_d}P\,d\mu(P)=0\right\}.
 \label{eq:M0-general-d}
\end{equation}
For $P\in\Proj_d$, the symbol $\delta_P$ denotes the Dirac measure at
$P$.
Taking the trace of the matrix constraint shows that every such measure
also has total mass zero.  Finally, define the norm dual to $\mathsf N$
under the trace pairing by
\[
 \mathsf N^*(Y)
 :=\sup_{\mathsf N(Z)\le1}|\Tr(YZ)|,
 \qquad Y\in\Herm_d^0.
\]
For a real continuous function $g$ and a subspace $V\subset C(\Proj_d)$,
write $\dist_\infty(g,V):=\inf_{v\in V}\|g-v\|_\infty$.

\begin{lemma}[Barycentric duality]
\label{lem:general-barycentric-duality}
For every continuous field $B:\Proj_d\to\Herm_d^0$,
\begin{align}
 \emix^{\mathsf N}(B)
 &=\max_{\mu\in\mathcal M_{0,d}}
    \mathsf N\!\left(\int_{\Proj_d}B\,d\mu\right),
 \label{eq:general-vector-duality}\\
 &=\max_{\mathsf N^*(Y)\le1}
    \dist_\infty\bigl(P\mapsto\Tr(YB(P)),\mathcal A_d\bigr).
 \label{eq:general-scalar-duality}
\end{align}
Moreover,
\begin{equation}
 \mathcal M_{0,d}
 =\left\{\frac12(\nu-\eta):
      \nu,\eta\in\Prob(\Proj_d),\ K_\nu=K_\eta\right\}.
 \label{eq:M0-general-ensembles}
\end{equation}
\end{lemma}

\begin{proof}
The inclusion from right to left in
\eqref{eq:M0-general-ensembles} is immediate.  Conversely, write the
Jordan decomposition of $\mu\in\mathcal M_{0,d}$ as
$\mu=\mu_+-\mu_-$.  Its zero mass implies that $\mu_+$ and $\mu_-$
have the same mass $m\le1/2$.  For an arbitrary
$\tau\in\Prob(\Proj_d)$, the measures
\[
 \nu:=2\mu_++(1-2m)\tau,
 \qquad
 \eta:=2\mu_-+(1-2m)\tau
\]
are probabilities with the same barycentre, and
$\mu=\tfrac12(\nu-\eta)$.  This proves
\eqref{eq:M0-general-ensembles} and then
\eqref{eq:general-vector-duality}.

The annihilator of $\mathcal A_d$ in the dual of
$C(\Proj_d;\mathbb R)$ is precisely the space of signed measures with
zero matrix moment.  The Hahn--Banach distance formula therefore gives
\[
 \dist_\infty(g,\mathcal A_d)
 =\max_{\mu\in\mathcal M_{0,d}}
   \left|\int_{\Proj_d}g\,d\mu\right|.
\]
Applying the dual representation of $\mathsf N$ and interchanging two
compact maxima proves \eqref{eq:general-scalar-duality}.  Weak-* compactness
of $\mathcal M_{0,d}$ also proves attainment.
\end{proof}

\subsection{Finite preparations and remote selection}

The measure formulation is convenient for duality, but preparations
with finitely many branches suffice. The first result replaces any
ensemble while preserving both its state and its instantaneous average
velocity. Its second assertion bounds the number of pure states needed
to attain the largest preparation discrepancy.

\begin{proposition}[Finite ensembles and optimal preparation pairs]
\label{prop:finite-support-general-d}
Let $B:\Proj_d\to\Herm_d^0$ be continuous.
\begin{enumerate}
\item For every $\nu\in\Prob(\Proj_d)$, there is a probability measure
$\widetilde\nu$ supported on at most $2(d^2-1)$ points such that
\[
 K_{\widetilde\nu}=K_\nu,
 \qquad
 \int B\,d\widetilde\nu=\int B\,d\nu.
\]
\item If $\emix^{\mathsf N}(B)>0$, the supremum in
\eqref{eq:general-mixed-defect} is attained by two ensembles $\nu$ and
$\eta$ whose union of supports contains at most $d^2+1$ pure states.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $n=d^2-1$ and identify the trace-one affine hyperplane with
$\Herm_d^0$ by $P\mapsto P-I_d/d$.  The set
\[
 \{(P-I_d/d,B(P)):P\in\Proj_d\}
 \subset\Herm_d^0\times\Herm_d^0\simeq\mathbb R^{2n}
\]
is compact and connected. Its convex hull is compact, and contains
$(K_\nu-I_d/d,\int B\,d\nu)$ as the barycentre of the corresponding
image measure. Connectedness allows the Fenchel--Bunt refinement of
Carath\'eodory's theorem to
represent every point in this convex hull by at
most $2n$ points~\cite{Eggleston}. This proves the
first assertion.

For the second, choose a maximiser $\mu_0\in\mathcal M_{0,d}$ in
\eqref{eq:general-vector-duality} and a norming matrix
$Y\in\Herm_d^0$ for $\int B\,d\mu_0$, so that
\[
 \mathsf N^*(Y)=1,\qquad
 \Tr\left(Y\int B\,d\mu_0\right)
 =\mathsf N\left(\int B\,d\mu_0\right).
\]
The maximum of the linear functional
$\lambda\mapsto\int\Tr(YB)\,d\lambda$ on $\mathcal M_{0,d}$ is
$\emix^{\mathsf N}(B)$, because it is bounded above by the vector
maximum and attains that value at $\mu_0$. Its maximising face is
nonempty, weak-* compact, and convex. By the Krein--Milman theorem it
has an extreme point $\mu$, which is also extreme in
$\mathcal M_{0,d}$ because it belongs to a face. This $\mu$ still
attains the vector maximum. The set
$\mathcal M_{0,d}$ is the intersection of the signed-measure unit ball
with the $d^2$ real constraints $\int P\,d\lambda=0$.  Dubins' theorem
\cite{Dubins} expresses such an extreme point as a convex combination of
at most $d^2+1$ extreme points of the measure ball, which are signed Dirac
masses.  Positivity of the maximum forces $\|\mu\|_{\TV}=1$.  Its zero
mass then gives $\|\mu_+\|=\|\mu_-\|=1/2$, so
$\nu=2\mu_+$ and $\eta=2\mu_-$ are the required probabilities.
\end{proof}

The Hughston--Jozsa--Wootters theorem identifies every finite
decomposition of $\bar\rho\in\mathcal D_d$ with a rank-one positive
operator-valued measure, or POVM, on the purifying ancillary
system~\cite{HJW}.
A rank-one POVM is a finite family of positive operators summing to the
identity, each nonzero member having rank one.
An ancilla of dimension $\operatorname{rank}\bar\rho\le d$ suffices to purify
$\bar\rho$, regardless of the number of POVM outcomes.

\paragraph{Qubit preparation resources.}
For a qubit,
Proposition~\ref{prop:finite-support-general-d} replaces every ensemble
by one on at most six pure states with the same density matrix and the
same averaged velocity. An optimal pair for a nonzero defect needs at
most five states in total. In the latter case the two supports are disjoint,
because they come from the positive and negative Jordan parts.  Neither
decomposition can contain only one state, because a pure density matrix is extreme.
Consequently each of the two alternative POVMs has at most three nonzero
outcomes. Each can be implemented as a projective measurement after
adjoining a qubit apparatus to the purifying qubit, by Naimark dilation.
A qutrit apparatus also suffices for the six-outcome
replacement above, since
$\mathbb C^2\otimes\mathbb C^3\simeq\mathbb C^6$.

\paragraph{Initial separation rate.}
Returning to arbitrary dimension, let
$F_t:\Proj_d\to\Proj_d$ be a Borel measurable pure-state evolution such that
\begin{equation}
 F_t(P)=P+tB(P)+o(t)
 \label{eq:pure-evolution-expansion}
\end{equation}
uniformly in $P$ as $t\downarrow0$.  The \emph{branchwise ensemble
extension} transports every pure branch and then averages with its initial
weight:
\begin{equation}
 \rho_\nu(t):=\int_{\Proj_d}F_t(P)\,d\nu(P).
 \label{eq:branchwise-extension}
\end{equation}
Let $\|A\|_1:=\Tr\sqrt{A^\dagger A}$ denote the trace norm and
$d_{\rm tr}(A,C):=\tfrac12\|A-C\|_1$ the trace distance between
density matrices.
We abbreviate the trace-norm defects by
$\epure^1:=\epure^{\|\cdot\|_1}$ and
$\emix^1:=\emix^{\|\cdot\|_1}$.

\begin{proposition}[Remote preparation and initial signalling strength]
\label{prop:remote-preparation}
For the trace-norm mixed defect,
\begin{equation}
 \emix^{1}(B)
 =\max_{K_\nu=K_\eta}
   \left.\frac d{dt}\right|_{0^+}
   d_{\rm tr}\bigl(\rho_\nu(t),\rho_\eta(t)\bigr).
 \label{eq:initial-signalling-strength}
\end{equation}
The maximum is attained by a pair remotely selectable from a single
purification of its common barycentre and whose combined support has at
most $d^2+1$ points.
\end{proposition}

\begin{proof}
For equal barycentres, uniformity in
\eqref{eq:pure-evolution-expansion} gives
\[
 \rho_\nu(t)-\rho_\eta(t)
 =t\left(\int B\,d\nu-\int B\,d\eta\right)+o(t)
\]
in trace norm.  The right derivative of the trace distance is therefore
half the trace norm of the velocity difference.  Maximising gives
\eqref{eq:initial-signalling-strength}.  If the defect vanishes, take
$\nu=\eta=\delta_P$ for any $P\in\Proj_d$.  Otherwise, finite remote
realisability follows from Proposition
\ref{prop:finite-support-general-d} and the HJW theorem.
\end{proof}

Concretely, let $S$ denote the sender's ancillary system and $R$ the
receiver's system. One prepares a purification
$|\Omega_{\bar\rho}\rangle_{SR}$ of the common state $\bar\rho$.
The sender encodes a binary choice by applying one of the two HJW
measurements on $S$ and discarding its outcome. At time zero the
receiver's unconditional state on $R$ is $\bar\rho$ for either choice.
Under \eqref{eq:branchwise-extension}, the two later states are
$\rho_\nu(t)$ and $\rho_\eta(t)$.  For equally likely choices, Helstrom's
formula~\cite{Helstrom} gives
\[
 p_{\rm guess}^{\rm opt}(t)
 =\frac12\left(1+d_{\rm tr}
   (\rho_\nu(t),\rho_\eta(t))\right).
\]
Thus $\emix^1(B)$ is the maximal initial trace-distance signalling
strength, and $\emix^1(B)/2$ is the initial growth rate of the optimal
guessing advantage above $1/2$.  This local quantity is not a channel
capacity or an information rate.  The interpretation is conditional on
the branchwise rule \eqref{eq:branchwise-extension}. HJW supplies remote
preparability but does not impose that nonlinear extension.  When the
remote choice and receiver's readout are spacelike separated, a positive
defect yields the usual superluminal ensemble-signalling protocol.  These
qualifications are the reason for distinguishing the present quantitative
statement from premise-free formulations of no-signalling
\cite{SimonBuzekGisin,BonaComment,SimonBuzekGisinReply,SvetlichnyCritique,CavalcantiMenicucciPienaar,RembielinskiCaban,FedidaKent}.

The initial separation rate of any tested pair with equal initial
barycentre gives a lower bound on $\emix^1(B)$. A small upper bound
requires control over all preparation pairs with equal barycentre.
The finite-support result proves that an
optimal pair exists with bounded support, but does not by itself locate
that pair experimentally or compute a global upper bound.

We now show what such a global upper bound implies for the field itself.
The central point is that all preparations will be compared with a common
generator, chosen independently of their barycentre.

\section{Quantitative rigidity on projective space}
\label{sec:projective-rigidity}

The proof has two steps. First, barycentric duality approximates a
continuous pure-state field by an affine field. Second, tangency
controls the distance of that affine field from a commutator. For
Hamiltonian fields the affine part is already a commutator, so the
first step alone gives an explicit constant.
Let $U(d)$ be the unitary group and let $m_d$ denote the
$U(d)$-invariant probability measure on $\Proj_d$.

\subsection{Affine reconstruction}

For $A,C\in\Herm_d$, the unitary moment identities
\begin{align}
 \int_{\Proj_d}Q\,dm_d(Q)&=\frac1d I_d,
 \label{eq:Haar-first-moment}\\
 \int_{\Proj_d}\Tr(AQ)\Tr(CQ)\,dm_d(Q)
 &=\frac{\Tr A\Tr C+\Tr(AC)}{d(d+1)}
 \label{eq:Haar-second-moment}
\end{align}
show that the $L^2(m_d)$-orthogonal projection onto $\mathcal A_d$ has
the reproducing kernel
\begin{equation}
 k_d(P,Q):=d(d+1)\Tr(PQ)-d.
 \label{eq:affine-reproducing-kernel}
\end{equation}
Indeed,
\begin{equation}
 g(P)=\int_{\Proj_d}k_d(P,Q)g(Q)\,dm_d(Q)
 \qquad(g\in\mathcal A_d).
 \label{eq:affine-reproducing-property}
\end{equation}
For a continuous matrix-valued field $B$, define the same projection
componentwise by
\begin{equation}
 (\Pi_{\le1}B)(P)
 :=\int_{\Proj_d}k_d(P,Q)B(Q)\,dm_d(Q).
 \label{eq:affine-field-projection}
\end{equation}

An affine field has the same average on all decompositions of a fixed
density matrix. The projection therefore extracts the part of the
velocity that can be described by the density matrix alone. Its residual
is measured by signed measures with zero barycentre, exactly the
differences of preparations appearing in the mixed defect.

The norm of $I-\Pi_{\le1}$ gives the error bound for this
reconstruction. The optimal rigidity constant additionally allows the
approximating generator to be chosen separately for each field, and is
therefore a different quantity.

\begin{lemma}[Exact reconstruction norm]
\label{lem:general-reconstruction-norm}
As an operator on scalar continuous functions with the uniform norm,
\begin{equation}
 \|I-\Pi_{\le1}\|_{\infty\to\infty}=A_d,
 \qquad
 A_d:=\frac{2d^d}{(d+1)^{d-1}}.
 \label{eq:Ad}
\end{equation}
Equivalently, the signed measure
\begin{equation}
 \nu_P:=\delta_P-k_d(P,Q)\,dm_d(Q)
 \label{eq:general-reconstruction-measure}
\end{equation}
annihilates $\mathcal A_d$ and has total variation $A_d$.
\end{lemma}

\begin{proof}
The annihilation statement is \eqref{eq:affine-reproducing-property}.
The atom and the absolutely continuous part in
\eqref{eq:general-reconstruction-measure} are mutually singular.  For
fixed $P$, the variable $u=\Tr(PQ)$ under $m_d$ has density
$(d-1)(1-u)^{d-2}\,du$ on $[0,1]$.  Since
$k_d(P,Q)=d((d+1)u-1)$ and its integral is one,
\begin{align*}
 \|\nu_P\|_{\TV}
 &=1+\int_0^1|d((d+1)u-1)|(d-1)(1-u)^{d-2}\,du\\
 &=2+2\int_0^{1/(d+1)}
       d(1-(d+1)u)(d-1)(1-u)^{d-2}\,du\\
 &=2+2\left(\frac{d^d}{(d+1)^{d-1}}-1\right)
 =\frac{2d^d}{(d+1)^{d-1}}.
\end{align*}
The Riesz representation theorem identifies this variation with the norm
of the functional $g\mapsto((I-\Pi_{\le1})g)(P)$ on
$C(\Proj_d;\mathbb R)$. Taking the supremum over $P$ gives the operator
norm, and the value is independent of $P$.
\end{proof}

\subsection{Affine tangency and general continuous fields}
\label{subsec:general-continuous-rigidity}

The reconstruction estimate does not require a Hamiltonian hypothesis.
To turn affine approximation into approximation by a commutator, we use
the following consequence of the classical classification of
automorphisms of the positive semidefinite cone.

\begin{lemma}[Linear fields tangent to the rank-one cone]
\label{lem:rank-one-tangent-linear}
Let $L:\Herm_d\to\Herm_d$ be real-linear, and suppose that
\begin{equation}
 (I_d-P)L(P)(I_d-P)=0
 \qquad(P\in\Proj_d).
 \label{eq:rank-one-cone-tangency}
\end{equation}
There is a complex $d\times d$ matrix $A$ such that
\begin{equation}
 L(X)=AX+XA^\dagger
 \qquad(X\in\Herm_d).
 \label{eq:rank-one-linear-generator}
\end{equation}
The matrix $A$ is unique up to addition of $i\beta I_d$, with
$\beta\in\mathbb R$. Conversely, every map of the form
\eqref{eq:rank-one-linear-generator} satisfies
\eqref{eq:rank-one-cone-tangency}.
\end{lemma}

\begin{proof}
Let $\mathcal C_d:=\{X\in\Herm_d:X\succeq0\}$ and
$\mathcal C_{d,1}:=\{rP:r>0,\ P\in\Proj_d\}$. At $P\in\Proj_d$,
the tangent space of $\mathcal C_{d,1}$ is
$\mathbb RP+T_P\Proj_d$. Put
\[
 a(P):=\Tr L(P),\qquad b(P):=L(P)-a(P)P.
\]
Condition \eqref{eq:rank-one-cone-tangency} and $\Tr b(P)=0$
imply that both diagonal blocks of $b(P)$, relative to
$\operatorname{ran}P\oplus\ker P$, vanish. Thus $b$ is a smooth tangent
field on the compact manifold $\Proj_d$, and its flow $P(t)$ exists for
every $t\in\mathbb R$. For $r_0>0$, set
\[
 r(t):=r_0\exp\!\left(\int_0^t a(P(s))\,ds\right).
\]
This is positive for every finite $t$, and $X(t):=r(t)P(t)$ satisfies
$\dot X=L(X)$. Uniqueness for this linear equation gives
$X(t)=e^{tL}X(0)$. Applying the same argument at negative times shows
that $e^{tL}$ maps $\mathcal C_{d,1}$ onto itself. Every positive
semidefinite matrix is a finite sum of elements of
$\mathcal C_{d,1}$, or is zero. Hence
\[
 e^{tL}\mathcal C_d=\mathcal C_d
 \qquad(t\in\mathbb R).
\]

By Schneider's classification~\cite[Theorem~2]{Schneider1965}, every
invertible real-linear automorphism of $\mathcal C_d$ is of the form
$X\mapsto SXS^\dagger$ or $X\mapsto SX^{\mathsf T}S^\dagger$, where
$S\in GL_d(\mathbb C)$ and ${\mathsf T}$ denotes transpose in a fixed
orthonormal basis. The congruence maps form a connected subgroup
$\mathcal G_d$. This subgroup is closed in the cone automorphism group:
if congruences associated with $S_n$ converge to a cone automorphism
$T$, their polar decompositions $S_n=R_nV_n$ satisfy
$R_n=(S_nS_n^\dagger)^{1/2}\to T(I_d)^{1/2}$, and compactness of the
unitary group supplies a convergent subsequence of $V_n$. For $d\ge2$,
transposition is not a congruence. Indeed, a congruence equal to
transposition would fix $I_d$ and all diagonal rank-one projectors, so
its matrix would be diagonal unitary. Its action on the real and
imaginary off-diagonal Hermitian matrix units then gives contradictory
requirements. Thus the two forms constitute disjoint closed cosets,
and $\mathcal G_d$ is the identity component of the cone automorphism
group. In particular, the path $e^{tL}$ lies in $\mathcal G_d$.

For completeness, the infinitesimal conclusion does not require choosing
arbitrary congruence representatives along this path. The smooth group
homomorphism
\[
 \Gamma:GL_d(\mathbb C)\longrightarrow\mathcal G_d,
 \qquad \Gamma(S)(X)=SXS^\dagger,
\]
has kernel $\{e^{i\theta}I_d:\theta\in\mathbb R\}$.
As a surjective homomorphism onto a closed matrix Lie subgroup, it is a
submersion. Its differential therefore maps onto the Lie algebra of
$\mathcal G_d$, and is explicitly
\[
 (d\Gamma)_{I_d}(A)(X)=AX+XA^\dagger.
\]
Since the derivative of $e^{tL}$ at zero is $L$,
\eqref{eq:rank-one-linear-generator} follows. If two matrices give the
same $L$, their difference $D$ satisfies $D+D^\dagger=0$ by taking
$X=I_d$, and then commutes with every Hermitian matrix. Hence
$D=i\beta I_d$ for some real $\beta$. The converse follows immediately
by multiplying \eqref{eq:rank-one-linear-generator} on both sides by
$I_d-P$.
\end{proof}

\begin{corollary}[Affine tangent fields]
\label{cor:affine-tangent-commutator}
Let $L:\Herm_d\to\Herm_d^0$ be real-linear. Then
$L(P)\in T_P\Proj_d$ for every $P\in\Proj_d$ if and only if there is
a unique $h\in\Herm_d^0$ such that
\[
 L(X)=-i[h,X]\qquad(X\in\Herm_d).
\]
\end{corollary}

\begin{proof}
Since $L(P)$ is traceless, the condition
$(I_d-P)L(P)(I_d-P)=0$ also gives
\[
 PL(P)P
 =\bigl(\Tr L(P)-\Tr((I_d-P)L(P)(I_d-P))\bigr)P=0.
\]
Thus, in the trace-zero setting, that condition is equivalent to
$L(P)\in T_P\Proj_d$. The lemma gives
$L(X)=AX+XA^\dagger$. Since $L$ has trace-zero values,
\[
 0=\Tr L(X)=\Tr\bigl((A+A^\dagger)X\bigr)
 \qquad(X\in\Herm_d),
\]
so $A+A^\dagger=0$. Write $A=-ih$ with $h$ Hermitian, and subtract
its scalar part to make $h$ traceless. Conversely, commutators have the
stated tangency and trace properties. A traceless Hermitian matrix
commuting with every rank-one projector is zero, which proves
uniqueness.
\end{proof}

We now keep the norm $\mathsf N$ on $\Herm_d^0$ fixed. Let
$\mathcal E_d$ be the finite-dimensional space of fields
$F:\Proj_d\to\Herm_d^0$ obtained by restricting real-linear maps
$L:\Herm_d\to\Herm_d^0$. Equivalently, these are the restrictions of
affine maps on the trace-one hyperplane. The restriction determines
$L$ uniquely because rank-one projectors span $\Herm_d$. For
$F\in\mathcal E_d$, define
\begin{align}
 \operatorname{dist}_{\infty,\mathsf N}(F,\mathscr U_d)
 &:=\inf_{U\in\mathscr U_d}\|F-U\|_{\infty,\mathsf N},
 \label{eq:affine-quotient-distance}\\
 \tau_{\mathsf N}(F)
 &:=\sup_{P\in\Proj_d}
    \inf_{V\in T_P\Proj_d}\mathsf N\bigl(F(P)-V\bigr).
 \label{eq:affine-tangency-defect}
\end{align}
All norms and distances in these definitions are taken in
$\Herm_d^0$. No norm on the full Hermitian space is required.
Both quantities are continuous seminorms on $\mathcal E_d$, invariant
under addition of an element of $\mathscr U_d$. The kernel of the
distance seminorm is $\mathscr U_d$ because this subspace is closed.
The kernel of $\tau_{\mathsf N}$ is the same subspace by
Corollary~\ref{cor:affine-tangent-commutator}. They therefore induce
norms on $\mathcal E_d/\mathscr U_d$. Equivalence of norms in finite
dimension gives
\begin{equation}
 \kappa_{d,\mathsf N}
 :=\sup_{F\in\mathcal E_d\setminus\mathscr U_d}
   \frac{\operatorname{dist}_{\infty,\mathsf N}(F,\mathscr U_d)}
        {\tau_{\mathsf N}(F)}<\infty.
 \label{eq:general-tangency-constant}
\end{equation}

Reconstruction first removes the dependence on the preparation. Its
affine output may fail to be a pure-state field because it need not be
tangent to $\Proj_d$. The quotient estimate then controls the correction
needed to restore tangency. The exact tangency
classification says that an affine field with traceless values that is
tangent at every pure state must be a single commutator field.

\begin{theorem}[Stability for continuous tangent fields]
\label{thm:general-continuous-stability}
For every norm $\mathsf N$ on $\Herm_d^0$ and every continuous
pure-state field $B:\Proj_d\to\Herm_d^0$,
\begin{equation}
 \begin{gathered}
 \emix^{\mathsf N}(B)
 \le\epure^{\mathsf N}(B)
 \le C^{\mathrm{gen}}_{d,\mathsf N}\emix^{\mathsf N}(B),
 \\
 C^{\mathrm{gen}}_{d,\mathsf N}:=A_d(1+\kappa_{d,\mathsf N}),
 \end{gathered}
 \label{eq:general-continuous-stability}
\end{equation}
where $A_d$ is given by Lemma~\ref{lem:general-reconstruction-norm}.
\end{theorem}

\begin{proof}
Set $F:=\Pi_{\le1}B$, using \eqref{eq:affine-field-projection}.
The reproducing kernel shows that $F\in\mathcal E_d$.
For each $P$, Lemma~\ref{lem:general-reconstruction-norm} gives an
affine-annihilating signed measure
$\delta_P-k_d(P,Q)\,dm_d(Q)$ of total variation $A_d$.
Barycentric duality therefore gives
\begin{equation}
 \|B-F\|_{\infty,\mathsf N}
 \le A_d\emix^{\mathsf N}(B).
 \label{eq:general-affine-reconstruction-error}
\end{equation}
Since $B(P)\in T_P\Proj_d$,
$\tau_{\mathsf N}(F)\le\|F-B\|_{\infty,\mathsf N}$. Consequently,
\begin{align*}
 \epure^{\mathsf N}(B)
 &\le\|B-F\|_{\infty,\mathsf N}
       +\operatorname{dist}_{\infty,\mathsf N}(F,\mathscr U_d)\\
 &\le(1+\kappa_{d,\mathsf N})\|B-F\|_{\infty,\mathsf N}\\
 &\le A_d(1+\kappa_{d,\mathsf N})\emix^{\mathsf N}(B).
\end{align*}
The other inequality is \eqref{eq:general-easy-comparison}.
\end{proof}

\begin{corollary}[Common kernel]
\label{cor:general-common-kernel}
For every norm $\mathsf N$ on $\Herm_d^0$ and every continuous
pure-state field $B$, the following are equivalent:
\[
 \emix^{\mathsf N}(B)=0,
 \qquad \epure^{\mathsf N}(B)=0,
 \qquad B\in\mathscr U_d.
\]
The traceless generator is then unique. No Hamiltonian hypothesis is
required.
\end{corollary}

\begin{proof}
The theorem equates the first two zero conditions. If the mixed defect
is zero, \eqref{eq:general-affine-reconstruction-error} gives
$B=\Pi_{\le1}B\in\mathcal E_d$, and its tangency gives
$B\in\mathscr U_d$ by Corollary~\ref{cor:affine-tangent-commutator}.
The converse and uniqueness are immediate.
\end{proof}

The constant in \eqref{eq:general-continuous-stability} is finite for
each fixed $d$ and $\mathsf N$. This quotient argument gives neither an
explicit value for $\kappa_{d,\mathsf N}$ nor a bound uniform over all
norms. The Hamiltonian hypothesis below gives the sharper explicit
constant $A_d$ directly, because in that case the affine projection is
already a commutator field.

\subsection{Hamiltonian fields and the explicit constant}
\label{subsec:Hamiltonian-fields}

Let $\Omega_{\FS,d}$ be the standard Fubini--Study symplectic form on
$\Proj_d$, equivalently its Kirillov--Kostant--Souriau form, with the
normalisation fixed below. Its normalised Liouville measure is $m_d$.
For $Y\in\Herm_d$, define the affine observable
\begin{equation}
 f_Y(P):=\Tr(YP).
 \label{eq:affine-observable}
\end{equation}
For $\Phi\in C^1(\Proj_d;\mathbb R)$, its Hamiltonian field
$B_\Phi$ is defined by
\begin{equation}
 \iota_{B_\Phi}\Omega_{\FS,d}=d\Phi,
 \label{eq:general-Hamiltonian-field}
\end{equation}
where $\iota$ denotes contraction of a differential form by a vector
field. We normalise the form so that
\begin{equation}
 B_{f_Y}(P)=-i[Y,P].
 \label{eq:KKS-normalisation}
\end{equation}
Concretely, let $\widetilde\Phi$ be any $C^1$ extension of $\Phi$ to a
neighbourhood of $\Proj_d$ in $\Herm_d$. Its gradient for the trace
pairing is determined by
$d\widetilde\Phi(P)[Z]=\Tr(\nabla\widetilde\Phi(P)Z)$. Then
\begin{equation}
 B_\Phi(P)=-i[\nabla\widetilde\Phi(P),P].
 \label{eq:state-dependent-hamiltonian}
\end{equation}
Two extensions have gradients differing by a normal vector to
$\Proj_d$, which commutes with $P$, so this formula is independent of
the extension. It writes the pure-state dynamics as a von Neumann
equation with a state-dependent Hamiltonian. The pure defect measures
the error in replacing its velocity by that of one fixed matrix $h$.
For example, if $h,O\in\Herm_d$ and $\lambda\in\mathbb R$, the
potential $\Phi(P)=\Tr(hP)+\tfrac\lambda2\Tr(OP)^2$ gives
\begin{equation}
 B_\Phi(P)=-i[h+\lambda\Tr(OP)O,P].
 \label{eq:state-dependent-Hamiltonian-example}
\end{equation}
Here the effective Hamiltonian depends on the expectation of $O$.
For a qubit, such a potential is a quadratic polynomial in the Bloch
vector. Its constant term does not affect the field, and its linear term
generates a rotation, which changes neither defect. Its quadratic part
is treated in Proposition~\ref{prop:quadratic-sector} and the cross-Kerr
example of Remark~\ref{rem:cross-kerr}.

With the convention $\{F,G\}:=dF(B_G)$, the affine observables form a
Lie algebra:
\begin{equation}
 \{f_Y,f_Z\}=f_{-i[Y,Z]}.
 \label{eq:affine-Poisson-bracket}
\end{equation}
For a smooth Hamiltonian $G$, Cartan's formula for the Lie derivative gives
$\mathcal L_{B_G}\Omega_{\FS,d}
=d(\iota_{B_G}\Omega_{\FS,d})=d^2G=0$. Its flow therefore preserves
the normalised Liouville measure, which is $m_d$. Differentiating the integral of a smooth
function $F$ along this flow gives
\begin{equation}
 \int_{\Proj_d}\{F,G\}\,dm_d=0
 \label{eq:Poisson-mean-zero}
\end{equation}
for smooth real functions $F$ and $G$.  Equations
\eqref{eq:affine-Poisson-bracket} and \eqref{eq:Poisson-mean-zero} are the
only symplectic facts needed in the explicit estimate.

\begin{proposition}[Affine part of a Hamiltonian field]
\label{prop:affine-part-Hamiltonian-field}
For $\Phi\in C^1(\Proj_d;\mathbb R)$, set
\begin{equation}
 S_\Phi:=\int_{\Proj_d}\Phi(Q)Q\,dm_d(Q),
 \qquad
 h_\Phi:=d(d+1)\left(S_\Phi-\frac{\Tr S_\Phi}{d}I_d\right).
 \label{eq:h-Phi-general-d}
\end{equation}
Then
\begin{align}
 \int_{\Proj_d}B_\Phi\,dm_d&=0,
 \label{eq:Hamiltonian-field-mean-zero}\\
 (\Pi_{\le1}B_\Phi)(P)&=-i[h_\Phi,P]
 \qquad(P\in\Proj_d).
 \label{eq:Hamiltonian-affine-part}
\end{align}
Thus the affine projection of a Hamiltonian pure-state field is one
von Neumann generator.
\end{proposition}

\begin{proof}
Suppose first that $\Phi$ is smooth.  For every $Y\in\Herm_d$,
\eqref{eq:Poisson-mean-zero} and
$\Tr(YB_\Phi)=\{f_Y,\Phi\}$ give
\[
 \Tr\!\left(Y\int B_\Phi\,dm_d\right)
 =\int\{f_Y,\Phi\}\,dm_d=0,
\]
which proves \eqref{eq:Hamiltonian-field-mean-zero}.  Next fix
$P\in\Proj_d$.  Invariance of $m_d$, the Leibniz rule, and antisymmetry
of the bracket give
\begin{align*}
 \Tr\!\left(Y\int f_P(Q)B_\Phi(Q)\,dm_d(Q)\right)
 &=\int f_P\{f_Y,\Phi\}\,dm_d\\
 &=\int\Phi\{f_P,f_Y\}\,dm_d\\
 &=\Tr\bigl(-i[P,Y]S_\Phi\bigr)
 =-i\Tr\bigl(Y[S_\Phi,P]\bigr).
\end{align*}
Since $Y$ is arbitrary,
\[
 \int_{\Proj_d}f_P(Q)B_\Phi(Q)\,dm_d(Q)=-i[S_\Phi,P].
\]
Combining this identity with the zero mean and
\eqref{eq:affine-field-projection} proves
\eqref{eq:Hamiltonian-affine-part}. The scalar part of $S_\Phi$ does not
affect the commutator. Choose smooth potentials converging to $\Phi$
in $C^1$. Their Hamiltonian fields converge uniformly to $B_\Phi$,
and their matrices in \eqref{eq:h-Phi-general-d} converge to
$h_\Phi$. Passing to the limit proves the result at the stated
regularity.
\end{proof}

\begin{theorem}[Explicit Hamiltonian stability]
\label{thm:general-dimensional-stability}
For every norm $\mathsf N$ on $\Herm_d^0$ and every
$\Phi\in C^1(\Proj_d;\mathbb R)$,
\begin{equation}
 \emix^{\mathsf N}(B_\Phi)
 \le\epure^{\mathsf N}(B_\Phi)
 \le A_d\emix^{\mathsf N}(B_\Phi),
 \qquad A_d=\frac{2d^d}{(d+1)^{d-1}}.
 \label{eq:general-dimensional-stability}
\end{equation}
\end{theorem}

\begin{proof}
Only the second inequality in
\eqref{eq:general-dimensional-stability} remains after
\eqref{eq:general-easy-comparison}.  Proposition
\ref{prop:affine-part-Hamiltonian-field} gives
$\Pi_{\le1}B_\Phi=U_{h_\Phi}$.  For fixed $P$, the normalised measure
$\nu_P/A_d$ belongs to $\mathcal M_{0,d}$.  Thus
\begin{align*}
 \mathsf N\bigl(B_\Phi(P)-U_{h_\Phi}(P)\bigr)
 &=\mathsf N\!\left(\int_{\Proj_d}B_\Phi\,d\nu_P\right)\\
 &\le A_d\emix^{\mathsf N}(B_\Phi)
\end{align*}
by Lemma~\ref{lem:general-barycentric-duality}.  Maximising over $P$ and
then minimising over $h$ proves the theorem.
\end{proof}

\begin{definition}[Optimal projective comparison constant]
For a norm $\mathsf N$ on $\Herm_d^0$, set
\begin{equation}
 C_{d,\mathsf N}^\star
 :=\sup_{\substack{\Phi\in C^1(\Proj_d;\mathbb R)\\
                   B_\Phi\notin\mathscr U_d}}
   \frac{\epure^{\mathsf N}(B_\Phi)}
        {\emix^{\mathsf N}(B_\Phi)}.
 \label{eq:CdN}
\end{equation}
\end{definition}

The ratio $\epure^{\mathsf N}(B_\Phi)/\emix^{\mathsf N}(B_\Phi)$
compares two distinct sizes: the uniform deviation from one von Neumann
generator and the ambiguity detected by equal-barycentre preparation
tests. For the trace norm, the denominator is the maximal initial
trace-distance separation rate under the fixed-weight rule. A large
ratio therefore quantifies how weakly preparation tests reveal a given
deviation from a single unitary generator.
The constant $C_{d,\mathsf N}^\star$ is the supremum of these ratios in
the Hamiltonian class.

Theorem~\ref{thm:general-dimensional-stability} gives
\begin{equation}
 1\le C_{d,\mathsf N}^\star
 \le\frac{2d^d}{(d+1)^{d-1}}.
 \label{eq:CdN-bound}
\end{equation}
The first values of the upper bound and its asymptotic behaviour are
\begin{equation}
 A_2=\frac83,
 \qquad A_3=\frac{27}{8},
 \qquad A_4=\frac{512}{125},
 \qquad A_d\sim\frac{2d}{e}.
 \label{eq:Ad-values}
\end{equation}
The same $A_d$ works for every norm, but the optimal constants need not be
norm-independent. For $d=2$, however, every norm invariant under unitary
conjugation on
$\Herm_2^0$ is a fixed multiple of every other one, because a traceless
Hermitian $2\times2$ matrix has spectrum $\{\lambda,-\lambda\}$.  Hence
all such norms give a common qubit constant, which we denote by
\[
 C_2^\star:=C_{2,\|\cdot\|_1}^\star.
\]
This proportionality fails when $d\ge3$.

The proof of Hamiltonian stability uses invariance of the normalised Liouville measure
and closure of the affine observables under the Poisson bracket.
This isolates the two structural features
one would need to reproduce the argument on other compact coadjoint
orbits.  Conversely, the growth of $A_d$ concerns the canonical affine
reconstructor. It remains open whether the optimal constants grow with
dimension.

\subsection{Optimality of universal one-point reconstruction}
\label{subsec:universal-reconstruction-general}

The preceding proof reconstructs the velocity left after removing its
canonical affine part. We now identify the exact scope of that method.
At a fixed pure state $P$, it uses one scalar signed measure, independent
of the Hamiltonian potential, to recover the entire matrix-valued
residual. The following result shows that the coefficient $A_d$ cannot
be reduced within this class of representations.

For $P\in\Proj_d$, a \emph{universal one-point reconstructor} is a
finite real signed Borel measure $\nu$ on $\Proj_d$ such that
\begin{equation}
 \begin{gathered}
 \int_{\Proj_d}Q\,d\nu(Q)=0,\\
 \int_{\Proj_d}B_\Phi(Q)\,d\nu(Q)
 =B_\Phi(P)-(\Pi_{\le1}B_\Phi)(P)
 \quad\bigl(\Phi\in C^1(\Proj_d;\mathbb R)\bigr).
 \end{gathered}
 \label{eq:general-universal-reconstructor}
\end{equation}
The first condition means that $\nu$ annihilates $\mathcal A_d$ and
therefore, after total-variation normalisation, is half a difference of
equal-barycentre preparations as in
Lemma~\ref{lem:general-barycentric-duality}.
Its total variation is the factor incurred when that representation
is estimated by the mixed defect.

\begin{proposition}[Unique universal reconstruction measure]
\label{prop:universal-reconstruction-general}
For every $d\ge2$ and every $P\in\Proj_d$, the unique measure satisfying
\eqref{eq:general-universal-reconstructor} is
\begin{equation}
 \nu_P=\delta_P-k_d(P,Q)\,dm_d(Q).
 \label{eq:unique-general-reconstructor}
\end{equation}
Consequently, every universal one-point reconstructor has total variation
\begin{equation}
 \|\nu_P\|_{\TV}=A_d=\frac{2d^d}{(d+1)^{d-1}}.
 \label{eq:optimal-general-reconstruction-cost}
\end{equation}
Uniqueness still holds if the first condition in
\eqref{eq:general-universal-reconstructor} is weakened to
$\nu(\Proj_d)=0$.
\end{proposition}

\begin{proof}
Taking the trace in $\int Q\,d\nu(Q)=0$ gives
$\nu(\Proj_d)=0$, since $\Tr Q=1$ on $\Proj_d$.
The measure $\nu_P$ has the required annihilation and total variation
by Lemma~\ref{lem:general-reconstruction-norm}. Its reconstruction
identity is the definition of $\Pi_{\le1}$ in
\eqref{eq:affine-field-projection}.

Suppose that $\nu$ has mass zero and satisfies the same reconstruction
identity, and put $\lambda:=\nu-\nu_P$. Then $\lambda(\Proj_d)=0$ and
\[
 \int_{\Proj_d}B_\Phi\,d\lambda=0
 \qquad\bigl(\Phi\in C^\infty(\Proj_d;\mathbb R)\bigr).
\]
For $Y\in\Herm_d$, write
$\mathcal L_Y\Phi:=d\Phi(B_{f_Y})$ for differentiation along the
linear Hamiltonian field $B_{f_Y}(Q)=-i[Y,Q]$. Antisymmetry of the
Poisson bracket gives
\[
 \Tr(YB_\Phi)=\{f_Y,\Phi\}=-\mathcal L_Y\Phi,
 \qquad
 \int_{\Proj_d}\mathcal L_Y\Phi\,d\lambda=0.
\]
This infinitesimal identity implies invariance under the unitary flow
$T_t^Y(Q):=e^{-itY}Qe^{itY}$. Indeed, for a smooth real function $f$,
compactness and finiteness of the measure justify differentiation under
the integral, and the flow commutes with its generating derivative:
\[
 \frac d{dt}\int_{\Proj_d}f(T_t^YQ)\,d\lambda(Q)
 =\int_{\Proj_d}\mathcal L_Y(f\circ T_t^Y)(Q)\,d\lambda(Q)=0.
\]
Density of smooth functions in the continuous functions extends this
invariance to every continuous $f$. Every unitary matrix is an
exponential of a skew-Hermitian matrix, so $\lambda$ is invariant under
all unitary conjugations.

Let $dU$ be normalised Haar measure on $U(d)$. The action of $U(d)$ on
$\Proj_d$ is transitive, so, for any continuous $f$, its group average
$\int_{U(d)}f(UQU^\dagger)\,dU$ is independent of $Q$ and equals
$\int_{\Proj_d}f\,dm_d$. Invariance of $\lambda$ and Fubini's theorem
therefore yield
\[
 \int_{\Proj_d}f\,d\lambda
 =\int_{\Proj_d}\int_{U(d)}f(UQU^\dagger)\,dU\,d\lambda(Q)
 =\lambda(\Proj_d)\int_{\Proj_d}f\,dm_d=0.
\]
Thus $\lambda=0$, proving uniqueness. The total variation was computed
in Lemma~\ref{lem:general-reconstruction-norm}.
\end{proof}

The mass condition fixes the freedom to add a multiple of $m_d$.
Indeed, \eqref{eq:Hamiltonian-field-mean-zero} implies that
$\nu_P+c\,m_d$ satisfies the reconstruction identity for every
$c\in\mathbb R$. These are all its solutions: subtracting the total
mass times $m_d$ reduces any solution to the mass-zero case.

The result concerns the recovery of the particular residual
$B_\Phi-\Pi_{\le1}B_\Phi$ by a scalar measure that works for every
Hamiltonian potential. It does not determine the optimal comparison
constant $C_{d,\mathsf N}^\star$: the best von Neumann generator can
differ from the canonical generator $h_\Phi$, and other arguments may
use the geometry of the field at several pure states. In particular,
the exact cost $A_d\sim2d/e$ of this universal reconstruction does not
prove that the optimal rigidity constants grow with dimension.

\subsection{A common unitary reference at finite times}
\label{subsec:finite-time}

The pure defect controls trajectories because its approximating generator
is the same at every pure state. Integrating this uniform velocity error
will compare every preparation with a common unitary evolution. We formulate
the consequence in trace
norm. Let $B$ be a continuous pure-state field on $\Proj_d$, and write
$\delta:=\emix^1(B)$.
The infimum defining $\epure^1(B)$ is attained by at least one
$h_\ast\in\Herm_d^0$.  Indeed, $h\mapsto\|U_h\|_{\infty,\|\cdot\|_1}$
is a norm on the finite-dimensional space $\Herm_d^0$, and
\[
 \|B-U_h\|_{\infty,\|\cdot\|_1}
 \ge\|U_h\|_{\infty,\|\cdot\|_1}
      -\|B\|_{\infty,\|\cdot\|_1}.
\]
Thus the continuous objective is coercive.  No uniqueness of
$h_\ast$ is needed below.

\begin{proposition}[Finite-time trace-distance comparison]
\label{prop:finite-time-trace}
Let $h_\ast$ attain $\epure^1(B)$, and write
$W_t:=\exp(-it h_\ast)$ for
$t\ge0$.  Every solution $P(t)\in\Proj_d$ of
$\dot P(t)=B(P(t))$ satisfies
\begin{equation}
 d_{\rm tr}\bigl(P(t),W_tP(0)W_t^\dagger\bigr)
 \le\min\{1,\tfrac12\epure^1(B)t\}.
 \label{eq:finite-time-pure}
\end{equation}
If $F_t:\Proj_d\to\Proj_d$ is Borel measurable for each $t$ and
$t\mapsto F_t(P)$ is a solution trajectory for each $P$, with
$F_0(P)=P$, then, for every $\nu\in\Prob(\Proj_d)$, the branchwise
ensemble state
$\rho_\nu(t):=\int_{\Proj_d}F_t(P)\,d\nu(P)$ satisfies
\begin{equation}
 d_{\rm tr}\bigl(\rho_\nu(t),W_tK_\nu W_t^\dagger\bigr)
 \le\min\{1,\tfrac12\epure^1(B)t\}.
 \label{eq:finite-time-ensemble}
\end{equation}
Consequently, if $K_\nu=K_\eta$, then
\begin{equation}
 d_{\rm tr}\bigl(\rho_\nu(t),\rho_\eta(t)\bigr)
 \le\min\{1,\epure^1(B)t\}.
 \label{eq:finite-time-preparation}
\end{equation}
In particular, for a Hamiltonian field $B=B_\Phi$, the uniform stability
estimate gives
\begin{align}
 d_{\rm tr}\bigl(\rho_\nu(t),W_tK_\nu W_t^\dagger\bigr)
 &\le\min\{1,\tfrac12 A_d\delta t\},
 \label{eq:finite-time-Hamiltonian-ensemble}\\
 d_{\rm tr}\bigl(\rho_\nu(t),\rho_\eta(t)\bigr)
 &\le\min\{1,A_d\delta t\}
 \qquad(K_\nu=K_\eta).
 \label{eq:finite-time-Hamiltonian}
\end{align}
\end{proposition}

\begin{proof}
In the interaction picture, $\widetilde P(t):=W_t^\dagger P(t)W_t$
satisfies
\[
 \frac d{dt}\widetilde P(t)
 =W_t^\dagger\bigl(B(P(t))+i[h_\ast,P(t)]\bigr)W_t.
\]
Unitary invariance of the trace norm and the definition of $h_\ast$
give $\|\dot{\widetilde P}(t)\|_1\le\epure^1(B)$. Integration and
division by two prove \eqref{eq:finite-time-pure}. Averaging
this estimate with the initial weights proves
\eqref{eq:finite-time-ensemble}.  For two ensembles with the same
barycentre, the reference state $W_tK_\nu W_t^\dagger$ is common, so
the triangle inequality gives \eqref{eq:finite-time-preparation}.
The bound by one holds because all the matrices compared are density
matrices. Finally, Theorem~\ref{thm:general-dimensional-stability}
gives $\epure^1(B_\Phi)\le A_d\delta$ and proves both Hamiltonian
bounds.
\end{proof}

The same generator also controls the velocity of every evolving
preparation. Since $B$ is bounded, differentiation under the integral gives
$\dot\rho_\nu(t)=\int B(F_t(P))\,d\nu(P)$, and hence
\begin{equation}
 \frac12\bigl\|\dot\rho_\nu(t)+i[h_\ast,\rho_\nu(t)]\bigr\|_1
 \le\frac12\epure^1(B).
 \label{eq:finite-time-velocity-residual}
\end{equation}
For $B=B_\Phi$, the right-hand side is at most $A_d\delta/2$.
Thus approximate preparation independence yields an approximate von
Neumann equation uniformly over preparations and times.

If $B$ is $C^1$, compactness of $\Proj_d$ gives a unique complete flow,
which supplies $F_t$ in the proposition.  For a merely continuous field,
the estimates hold for each chosen solution and for every measurable
family of such solutions. They do not require uniqueness.  In particular,
$\Phi\in C^1(\Proj_d)$ makes $B_\Phi$ continuous but does not, by
itself, supply a unique flow.  Smoothness of $\Phi$, or more generally
local Lipschitz regularity of $B_\Phi$, is sufficient.

The equal-barycentre condition in the definition of $\emix$ holds
initially and need not persist.  One therefore cannot iterate the
instantaneous mixed-defect estimate on the two evolved ensembles as if
they still had the same barycentre.  The common unitary reference avoids
this issue: its uniform residual is bounded at every point visited by
every branch. More generally, any comparison
$\epure^1(B)\le C\delta$ in trace norm replaces $A_d$ by $C$ in
\eqref{eq:finite-time-Hamiltonian}.  A comparison proved for a different
matrix norm must first be converted to trace norm before it gives a
bound for $d_{\rm tr}$.

The bound \eqref{eq:finite-time-Hamiltonian} is strictly below the
universal bound one when $A_d\delta t<1$, and guarantees a small
deviation when $A_d\delta t\ll1$. Since $\delta$ has the dimension of
an inverse time, $1/(A_d\delta)$ is the corresponding time scale
when $\delta>0$. It is an accumulated error estimate
relative to one unitary evolution.  It makes no assertion about
Lyapunov exponents or sensitivity to changes in the initial state.

\section{Multiplicative reweighting and conditional dynamics}
\label{sec:reweighting}

The fixed-weight extension in Section~\ref{sec:general-defects} is one
prescription for transporting an ensemble.  Conditional evolution supplies
another: each pure branch evolves, but its relative weight changes with
its rate of amplification or survival. Such rules arise when evolution
is conditioned on an event, for instance survival in the presence of
loss. Branches more likely to survive then gain relative weight.
The relevant closed dynamics can therefore change when the weights are
allowed to evolve. We classify exact preparation independence of the
initial velocity for this prescription, without imposing a Hamiltonian
hypothesis on the pure-state field.
Throughout this section, $B:\Proj_d\to\Herm_d^0$ is a continuous tangent
field on the whole pure-state manifold and $g:\Proj_d\to\mathbb R$ is a
continuous real function.

For a finite initial ensemble
$\nu=\sum_{j=1}^n p_j\delta_{P_j}$, with $p_j\ge0$ and
$\sum_jp_j=1$, let $P_j(0)=P_j$. The multiplicative prescription is
\begin{equation}
 \begin{aligned}
 \dot P_j(t)=B(P_j(t)),\qquad
 \dot w_j(t)=g(P_j(t))w_j(t),\qquad w_j(0)=p_j,
 \\
 \rho_\nu(t)=\frac{\sum_jw_j(t)P_j(t)}{Z_\nu(t)},
 \quad Z_\nu(t):=\sum_jw_j(t).
 \end{aligned}
 \label{eq:reweighting-prescription}
\end{equation}
The scalar $Z_\nu$ is an unnormalised mass and may exceed one. Its
interpretation as a success probability requires an additional
contraction condition, specified below. Differentiating at time
zero gives
\begin{equation}
 V_{B,g}(\nu)
 :=\int_{\Proj_d}\bigl(B(P)+g(P)P\bigr)\,d\nu(P)
       -K_\nu\int_{\Proj_d}g(P)\,d\nu(P).
 \label{eq:weighted-initial-velocity}
\end{equation}
This formula defines the initial-velocity functional for every
$\nu\in\Prob(\Proj_d)$ without assuming uniqueness of an ODE with merely
continuous coefficients. For pairs satisfying the closure condition,
the classification below implies smoothness and gives the unique global
flow.

\begin{theorem}[Exact closure with multiplicative reweighting]
\label{thm:exact-weighted-closure}
For continuous $B$ and $g$ as above, the following statements are
equivalent.
\begin{enumerate}
\item For all $\nu,\eta\in\Prob(\Proj_d)$ with $K_\nu=K_\eta$,
\begin{equation}
 V_{B,g}(\nu)=V_{B,g}(\eta).
 \label{eq:weighted-closure-condition}
\end{equation}
It is equivalent to require this only for finite ensembles.
\item There is a matrix $A\in M_d(\mathbb C)$ such that, for every
$P\in\Proj_d$,
\begin{align}
 g(P)&=\Tr\bigl((A+A^\dagger)P\bigr),
 \label{eq:weighted-g-classification}\\
 B(P)&=AP+PA^\dagger
       -\Tr\bigl((A+A^\dagger)P\bigr)P.
 \label{eq:weighted-B-classification}
\end{align}
The matrix $A$ is unique modulo addition of $i\beta I_d$ with
$\beta\in\mathbb R$.
\end{enumerate}
In particular, $g$ is the restriction of an affine observable and
$C(P):=B(P)+g(P)P$ is the restriction of the real-linear map
\begin{equation}
 L(X)=AX+XA^\dagger,\qquad X\in\Herm_d.
 \label{eq:weighted-linear-lift}
\end{equation}
The resulting closed equation on density matrices is
\begin{equation}
 \dot\rho=A\rho+\rho A^\dagger
       -\Tr\bigl((A+A^\dagger)\rho\bigr)\rho.
 \label{eq:weighted-density-equation}
\end{equation}
\end{theorem}

\begin{proof}
Assume first that \eqref{eq:weighted-closure-condition} holds for finite
ensembles.  Fix two such ensembles $\nu,\eta$ with common barycentre
$K$, and set
\[
 c:=\int g\,d\nu-\int g\,d\eta,\qquad
 D:=\int C\,d\nu-\int C\,d\eta.
\]
Equation~\eqref{eq:weighted-initial-velocity} gives $D=cK$.
Choose $R\in\Proj_d$ with $R\ne K$, which is possible because $d\ge2$.
For $0<s<1$, the finite ensembles
\[
 \nu_s:=(1-s)\nu+s\delta_R,\qquad
 \eta_s:=(1-s)\eta+s\delta_R
\]
have common barycentre $K_s=(1-s)K+sR$.  Their differences of $C$- and
$g$-averages are $(1-s)D$ and $(1-s)c$.  Applying closure to this pair
and dividing by $1-s$ gives $D=cK_s$.  Subtracting $D=cK$ yields
$sc(R-K)=0$.  Thus $c=0$ and then $D=0$.

Consequently, both $g$ and $C$ have equal averages on every two finite
ensembles with the same barycentre.  Every real relation
$\sum_j a_jP_j=0$ among rank-one projectors also satisfies
$\sum_j a_j=0$, by taking the trace.  Unless all coefficients vanish,
its positive and negative parts have the same positive total mass and
give two such ensembles after division by that mass.  The corresponding
relations $\sum_j a_jg(P_j)=0$ and $\sum_j a_jC(P_j)=0$ therefore hold.
Since rank-one projectors span $\Herm_d$ over $\mathbb R$, $g$ and $C$
extend uniquely to a real-linear functional and a real-linear map,
respectively.  Hence
\[
 g(P)=\Tr(GP),\qquad C(P)=L(P)
\]
for a unique $G\in\Herm_d$ and a unique real-linear
$L:\Herm_d\to\Herm_d$.

Put $P^\perp:=I_d-P$. Tangency of $B$ implies
$P^\perp B(P)P^\perp=0$, so $P^\perp L(P)P^\perp=0$.
Lemma~\ref{lem:rank-one-tangent-linear} gives
$L(X)=AX+XA^\dagger$ with $A$ unique modulo $i\mathbb R I_d$.
Taking the trace of $L(P)=B(P)+g(P)P$ gives
$g(P)=\Tr((A+A^\dagger)P)$, proving
\eqref{eq:weighted-g-classification}--\eqref{eq:weighted-B-classification}.

Conversely, substituting these formulas into
\eqref{eq:weighted-initial-velocity} gives
\[
 V_{B,g}(\nu)
 =AK_\nu+K_\nu A^\dagger
  -\Tr\bigl((A+A^\dagger)K_\nu\bigr)K_\nu.
\]
This depends only on $K_\nu$, for every Borel probability measure $\nu$.
It also proves \eqref{eq:weighted-density-equation} and the equivalence
between the finite and general formulations.
\end{proof}

\subsection{Normalised congruences and the fixed-weight limit}

For the classified pair $(B,g)$, let $M_t:=e^{tA}$.  The pure-state flow,
branch mass, and density-matrix flow are
\begin{align}
 P(t)&=\frac{M_tPM_t^\dagger}{s_t(P)},
 &s_t(P)&:=\Tr(M_tPM_t^\dagger)>0,
 \label{eq:weighted-pure-solution}\\
 \rho(t)&=\frac{M_t\rho_0M_t^\dagger}
                   {\Tr(M_t\rho_0M_t^\dagger)}.
 \label{eq:weighted-mixed-solution}
\end{align}
Indeed, differentiating the numerator gives the linear equation
$\dot X=AX+XA^\dagger$, and differentiating its trace gives
$\dot s_t(P)=g(P(t))s_t(P)$.  Since $M_t$ is invertible, all
denominators are positive for every $t\in\mathbb R$.  These formulas
give the unique global solutions.  For an initial ensemble $\nu$, they
also give
\begin{equation}
 Z_\nu(t)=\int s_t(P)\,d\nu(P)
         =\Tr(M_tK_\nu M_t^\dagger).
 \label{eq:weighted-total-mass}
\end{equation}

This description is the infinitesimal counterpart of established
classifications.  Schneider's theorem classifies real-linear
automorphisms of the positive semidefinite Hermitian cone as
$X\mapsto MXM^\dagger$ or $X\mapsto MX^{\mathsf T}M^\dagger$, with
$M$ invertible~\cite[Theorem~2]{Schneider1965}.  After normalisation,
He, Hou, and Li classify the corresponding bijections of the state
space by preservation of line segments~\cite[Theorem~1]{HeHouLi}.
Their classification includes $d=2$.  The transpose alternative is in
the other component and does not occur in a continuous flow starting at
the identity.  Theorem~\ref{thm:exact-weighted-closure} supplies an
initial-velocity criterion for this known class.  The constant-rate case
below corresponds to the affine state-space automorphisms described by
Kadison~\cite{Kadison1965} and recalled in~\cite{HeHouLi}.

Adding a real constant $c$ to $g$ adds $cX$ to the linear lift $L$ and
replaces $A$ by $A+(c/2)I_d$.  It multiplies $Z_\nu(t)$ by $e^{ct}$
and leaves all normalised states and relative weights unchanged.
In particular, if $g(P)\equiv c$, then
$A+A^\dagger=cI_d$, and
\begin{equation}
 A=\frac c2I_d-ih,\qquad
 B(P)=-i[h,P],\qquad h\in\Herm_d.
 \label{eq:weighted-constant-rate}
\end{equation}
One may choose $h$ traceless, making it unique.  Thus a constant
amplification rate changes only the unnormalised mass.  The convention
$g\equiv0$ recovers the fixed-weight von Neumann case and the exact
classification in Corollary~\ref{cor:general-common-kernel}.

\subsection{The covariance equation and conditional weights}

Writing $A=-iH-\Gamma$ with $H,\Gamma\in\Herm_d$ turns
\eqref{eq:weighted-density-equation} into the covariance equation of
Brody and Graefe~\cite[Eq.~(1)]{BrodyGraefe2012},
\begin{equation}
 \dot\rho=-i[H,\rho]-\{\Gamma,\rho\}_+
                  +2\Tr(\Gamma\rho)\rho,
 \qquad \{X,Y\}_+:=XY+YX.
 \label{eq:covariance-equation}
\end{equation}
Its pure restriction is globally smooth and is given by
\begin{equation}
 B(P)=-i[H,P]-\{\Gamma,P\}_++2\Tr(\Gamma P)P,
 \qquad g(P)=-2\Tr(\Gamma P).
 \label{eq:covariance-pure-rate}
\end{equation}
The term involving $\Gamma$ is the negative gradient of
$P\mapsto\Tr(\Gamma P)$ for the Fubini--Study metric, up to a positive
normalisation factor.  Unless
$\Gamma$ is scalar, this field is not Hamiltonian for the standard
Fubini--Study symplectic form. Indeed, Hamiltonian fields have zero mean
by \eqref{eq:Hamiltonian-field-mean-zero}, whereas
\begin{equation}
 \int_{\Proj_d}B(P)\,dm_d(P)
 =-\frac{2}{d+1}
    \left(\Gamma-\frac{\Tr\Gamma}{d}I_d\right).
 \label{eq:covariance-field-mean}
\end{equation}
Here one uses $\int P\,dm_d=I_d/d$ and
$\int\Tr(\Gamma P)P\,dm_d=(\Gamma+(\Tr\Gamma)I_d)/(d(d+1))$.
The general tangent-field estimate applies to this field under the
fixed-weight prescription. Proposition~\ref{prop:qubit-covariance-defects}
computes both defects exactly for a qubit and exhibits two preparations
of the maximally mixed state attaining the initial separation rate.

To see exactly where the two prescriptions differ, put
$\gamma(P):=\Tr(\Gamma P)$.  For an ensemble with barycentre $K$,
the fixed-weight average is
\[
 \int B(P)\,d\nu(P)
 =-i[H,K]-\{\Gamma,K\}_++2\int\gamma(P)P\,d\nu(P).
\]
The initial change in the relative weights contributes
\[
 \int g(P)P\,d\nu(P)-K\int g(P)\,d\nu(P)
 =-2\int\gamma(P)P\,d\nu(P)+2\Tr(\Gamma K)K.
\]
The ensemble-dependent terms cancel, leaving
\eqref{eq:covariance-equation}.  At finite times, with
$M_t=e^{-i(H-i\Gamma)t}$, this cancellation is expressed by
\begin{equation}
 \begin{aligned}
 \rho_\nu(t)=\sum_j q_j(t)P_j(t),\qquad
 q_j(t)=\frac{p_js_t(P_j)}{\sum_kp_ks_t(P_k)},
 \\
 \dot q_j(t)=q_j(t)\left(g(P_j(t))-\sum_kq_k(t)g(P_k(t))\right).
 \end{aligned}
 \label{eq:covariance-updated-weights}
\end{equation}
Thus normalising the evolved density matrix updates the ensemble weights.
For a conditional operation, these are the weights after selection.
When $\Gamma\succeq0$ and $t\ge0$, $M_t$ is a contraction and
$Z_\nu(t)\le1$ can be interpreted as its success probability.  For
general gain and loss, $Z_\nu(t)$ is only a positive mass.  Adding a
sufficiently large scalar multiple of $I_d$ to $\Gamma$ makes it
positive semidefinite without changing the normalised evolution, but it
does change the success probabilities.  A conditional implementation
also has a success flag and complementary outcomes, so its normalised
state evolution alone is not an unconditional channel.

Brody, Gustavsson, and Hughston explicitly argue that mixed-state dynamics
need not be deduced from pure-state dynamics by fixed-weight
averaging~\cite[Eqs.~(24)--(25)]{BrodyGustavssonHughston}.
Their constrained constructions also need not give Hamiltonian fields
for the standard Fubini--Study form on all of $\Proj_d$.  The
tangent-field results of this paper require a continuous tangent field
on the whole $\Proj_d$. If a pure restriction is initially defined only
on a subset, they apply to any chosen global continuous tangent
extension, with defects computed for that extension. Such an extension
is unique when the initial domain is dense. A formula given only on a
constraint surface or away from singularities does not automatically
supply such a global continuous tangent extension.

The next section addresses a separate modelling question: when an
ambient Hamiltonian system induces a Hamiltonian field on pure states.
Its reduction will return us to the fixed-weight setting, where the
quantitative estimates of Section~\ref{sec:projective-rigidity} apply.

\section{Hamiltonian reduction on a preserved shell}
\label{sec:shell}

We now derive the projective field from a smooth Hamiltonian system on
$\mathbb C^d$. This construction explains how the intrinsic estimates
apply to an ambient model and fixes the scale relating its moments to
density matrices. Preservation of one norm shell suffices for reduction
to projective space. Phase invariance on that shell follows from its
preservation, and the Hamiltonian need not be polynomial.
The quotient of a fixed norm shell by the phase action is the
projective-space instance of symplectic reduction
\cite{MarsdenWeinstein}. The proof below specifies the normalisation
and uses only preservation of the selected shell.
Let $z\in\mathbb C^d$, put
\[
 Q(z):=zz^\dagger,
 \qquad \Tr Q(z)=|z|^2,
\]
and fix $c>0$.  The shell and its normalised projective quotient are
\[
 S_c:=\{z:|z|^2=c\},
 \qquad
 p_c(z):=\frac1cQ(z)\in\Proj_d.
\]
We use
\begin{equation}
 \{z^a,z^b\}=\{\overline z^{\,a},\overline z^{\,b}\}=0,
 \qquad
 \{z^a,\overline z^{\,b}\}=-i\delta^{ab},
 \qquad
 \mathcal X_H(F):=\{F,H\}.
 \label{eq:ambient-Poisson-convention}
\end{equation}
Equivalently, with
$\omega_{\mathbb C^d}:=i\sum_{a=1}^d dz^a\wedge d\overline z^{\,a}$,
one has $\iota_{\mathcal X_H}\omega_{\mathbb C^d}=dH$.

\begin{proposition}[Reduction of a preserved shell]
\label{prop:preserved-shell-reduction}
Let $H$ be a smooth real Hamiltonian on a neighbourhood of $S_c$, and
assume only
\begin{equation}
 \mathcal X_H(z)\in T_zS_c
 \qquad(z\in S_c).
 \label{eq:shell-preservation}
\end{equation}
Then the following conclusions hold.
\begin{enumerate}
\item There is a unique smooth $\Phi:\Proj_d\to\mathbb R$ such that
\begin{equation}
 H|_{S_c}=\Phi\circ p_c.
 \label{eq:H-descends}
\end{equation}
\item The vector
\begin{equation}
 b_H(z):=dQ_z\bigl(\mathcal X_H(z)\bigr)
 \label{eq:induced-velocity}
\end{equation}
depends only on $Q(z)$. It therefore defines a tangent field $B_H$ on
$c\Proj_d=Q(S_c)$ by $B_H(Q(z)):=b_H(z)$.
\item The normalised field
\begin{equation}
 \widehat B_H(P):=\frac1cB_H(cP)
 \label{eq:normalised-shell-field}
\end{equation}
is the intrinsic Hamiltonian field
\begin{equation}
 \widehat B_H=B_{\Phi/c}
 \label{eq:shell-projective-potential}
\end{equation}
with the convention of \eqref{eq:general-Hamiltonian-field}.
\end{enumerate}
\end{proposition}

\begin{proof}
Condition \eqref{eq:shell-preservation} is equivalent to
$\{|z|^2,H\}=0$ on $S_c$. The Hamiltonian $z\mapsto|z|^2$
generates the phase action through $\mathcal X_{|\cdot|^2}(z)=-iz$.
Thus $H|_{S_c}$ is constant on its orbits. These orbits are precisely
the fibres of $p_c$, proving \eqref{eq:H-descends}.

Let $w=e^{i\theta}z$ and write $g_\theta v=e^{i\theta}v$.  Phase
invariance of $H|_{S_c}$ and of the ambient symplectic form gives, for
$v\in T_zS_c$,
\[
 \omega_{\mathbb C^d,w}\bigl(
 \mathcal X_H(w)-g_\theta\mathcal X_H(z),g_\theta v\bigr)=0.
\]
Both terms are tangent to $S_c$, and the kernel of the restricted form at
$w$ is $\mathbb R\,iw$.  Moreover,
\[
 dQ_w(g_\theta v)=dQ_z(v),
 \qquad dQ_w(iw)=0.
\]
Therefore $b_H(w)=b_H(z)$, proving factorisation and tangency.

The restricted form on $S_c$ descends through $Q$ to a symplectic form
$\varpi_c$ on $c\Proj_d$.  It satisfies
$\iota_{B_H}\varpi_c=d\widetilde\Phi$, where
$\widetilde\Phi(cP):=\Phi(P)$.  Under the scaling $cP\mapsto P$, this
form becomes $c\Omega_{\FS,d}$.  The resulting equation is
$\iota_{\widehat B_H}\Omega_{\FS,d}=d(\Phi/c)$, which is
\eqref{eq:shell-projective-potential}.  The scaling factor can also be
checked directly with $H(z)=z^\dagger hz$: then
$\Phi(P)=c\Tr(hP)$ and $\widehat B_H(P)=-i[h,P]$.
As $h$ varies, these commutator fields span every tangent space of
$\Proj_d$, so this calculation determines the reduced form pointwise.
\end{proof}

For $Y\in\Herm_d$, the phase-invariant quadratic observable
$a_Y(z):=z^\dagger Yz$ depends only on $Q(z)$. An ensemble
$\nu\in\Prob(c\Proj_d)$ assigns it expectation
\[
 \int_{c\Proj_d}\Tr(YQ)\,d\nu(Q)=\Tr(YK_\nu),
 \qquad K_\nu:=\int_{c\Proj_d}Q\,d\nu(Q).
\]
An observer retaining only these expectations therefore retains exactly
the moment matrix $K_\nu$. This does not determine the full probability
distribution of each quadratic observable or the expectations of
non-phase-invariant real quadratic forms. Here $\Tr K_\nu=c$, and the
corresponding density matrix is $K_\nu/c$.

The moment description is classical. Interpreting trace distance between
the normalised moment matrices through optimal quantum discrimination
additionally uses the operational quantum setting of
Section~\ref{sec:general-defects}. Under classical pushforward with fixed
weights, the initial velocity of $K_\nu$ is $\int B_H\,d\nu$.
Barycentric closure means that this velocity is the
same for every two ensembles with the same $K_\nu$.  Proposition
\ref{prop:preserved-shell-reduction} shows that the intrinsic results of
Sections~\ref{sec:general-defects}--\ref{sec:projective-rigidity} apply to
every smooth shell-preserving ambient Hamiltonian. Factorisation and
Hamiltonianity of the quotient field follow from the reduction.

For example, set $\delta_H:=\emix^{\mathsf N}(\widehat B_H)$ for the
normalised field. Theorem~\ref{thm:general-dimensional-stability} gives
a single $h\in\Herm_d^0$ such that
\begin{equation}
 \sup_{Q\in c\Proj_d}
 \mathsf N\bigl(B_H(Q)+i[h,Q]\bigr)
 \le cA_d\delta_H.
 \label{eq:shell-quantitative-comparison}
\end{equation}
Indeed, substitute $Q=cP$ and use
$B_H(cP)=c\widehat B_H(P)$. Thus the shell scale multiplies both
velocities and their errors by $c$. In trace norm, the corresponding
normalised moments $K_\nu/c$ satisfy the finite-time estimates of
Proposition~\ref{prop:finite-time-trace}. Exact closure has the
following stronger description at the level of the ambient Hamiltonian.

\begin{corollary}[Exact shell closure and lifting]
\label{cor:exact-shell-closure}
Let $H$ be as in Proposition~\ref{prop:preserved-shell-reduction}.  The
following statements are equivalent.
\begin{enumerate}
\item Equal-barycentre ensembles on $c\Proj_d$ have equal averaged
$B_H$-velocities.
\item There is a unique $h\in\Herm_d^0$ such that
\begin{equation}
 B_H(Q)=-i[h,Q]
 \qquad(Q\in c\Proj_d).
 \label{eq:exact-shell-velocity}
\end{equation}
\item There are unique $h\in\Herm_d^0$ and $\gamma\in\mathbb R$ such
that
\begin{equation}
 H(z)=z^\dagger hz+\gamma
 \qquad(z\in S_c).
 \label{eq:exact-shell-Hamiltonian}
\end{equation}
\end{enumerate}
The closed equation is $\dot K=-i[h,K]$.
\end{corollary}

\begin{proof}
After division by $c$, the first condition is
$\emix^{\mathsf N}(B_{\Phi/c})=0$ for any norm $\mathsf N$.
Corollary~\ref{cor:general-common-kernel} yields
$B_{\Phi/c}=U_h$ for a unique traceless $h$, which is equivalent to
\eqref{eq:exact-shell-velocity}.  Since
$B_{\Phi/c}=B_{f_h}$, non-degeneracy of $\Omega_{\FS,d}$ gives
$d(\Phi/c-f_h)=0$.  Connectedness of $\Proj_d$ therefore gives
$\Phi(P)=c\Tr(hP)+\gamma$.  With $P=p_c(z)$ this is exactly
\eqref{eq:exact-shell-Hamiltonian}.  The converse is immediate, and the
trace-zero convention gives uniqueness.
\end{proof}

The conclusion determines the restriction of $H$ to the preserved shell,
not its transverse dependence.  The phase direction, along which $Q$ is
constant, is no obstruction, because $H|_{S_c}$ is phase invariant.

The quantitative estimates control projective velocity fields and, under
the stated flow assumptions, trace distances between evolved states.
They do not by themselves give bounds on measurable energy shifts or
calibrate coefficients in an ambient Hamiltonian. Such an application
requires a specified physical model and a relation between its parameters
and the projective field.

\section{Qubit examples}
\label{sec:qubit-framework}

Two qubit examples make the preceding distinctions explicit. The
non-Hamiltonian part of the covariance field has pure defect twice its
mixed defect under fixed-weight averaging. A quadratic Hamiltonian
potential, including the cross-Kerr reduction, has equal defects. We
first give the Bloch dictionary so that these values can be read in the
normalisation of Definition~\ref{def:general-defects}.

\subsection{Bloch coordinates and the shell scale}

Set $d=2$. In this section, $|\cdot|$, $\cdot$, and $\times$ denote
the Euclidean norm, inner product, and cross product on $\mathbb R^3$.
Let $\Sph:=\{r\in\mathbb R^3:|r|=1\}$, and let $d\omega$ be its
rotation-invariant probability measure. The Pauli matrices
$\boldsymbol\sigma=(\sigma_1,\sigma_2,\sigma_3)$ parametrise pure states by
\begin{equation}
 P(r)=\frac12(I_2+r\cdot\boldsymbol\sigma).
 \label{eq:Bloch-parametrisation}
\end{equation}
The pull-back of $\Omega_{\FS,2}$ is half the oriented area form
$\Omega_r(u,v)=r\cdot(u\times v)$ on $T_r\Sph=r^\perp$.
Consequently, if $\nabla_{\Sph}\psi$ is the spherical gradient of
$\psi\in C^1(\Sph;\mathbb R)$, then
\begin{equation}
 X_\psi(r):=\nabla_{\Sph}\psi(r)\times r,
 \qquad \iota_{X_\psi}\Omega=d\psi.
 \label{eq:Hamiltonian-field}
\end{equation}
For $\Phi\in C^1(\Proj_2;\mathbb R)$, the corresponding formulas are
\begin{equation}
 \psi(r)=2\Phi(P(r)),\qquad
 B_\Phi(P(r))=\frac12X_\psi(r)\cdot\boldsymbol\sigma.
 \label{eq:intrinsic-Bloch-potential}
\end{equation}
An ambient gradient of an extension of $\psi$ can be used in
\eqref{eq:Hamiltonian-field}, since its radial part disappears in the
cross product.

More generally, every continuous pure-state field has the form
$B(P(r))=\tfrac12X(r)\cdot\boldsymbol\sigma$ for a unique continuous
tangent field $X$ on $\Sph$. For $a\in\mathbb R^3$ put
$R_a(r):=a\times r$. With $h=\tfrac12a\cdot\boldsymbol\sigma$,
the Pauli identities give
\[
 -i[h,P(r)]=\frac12R_a(r)\cdot\boldsymbol\sigma,
 \qquad
 \left\|\frac12v\cdot\boldsymbol\sigma\right\|_1=|v|.
\]
Write $\|X\|_\infty:=\max_{r\in\Sph}|X(r)|$ and
$\bar\nu:=\int_{\Sph}r\,d\nu(r)$ for $\nu\in\Prob(\Sph)$.
The trace-norm defects of $B$, abbreviated as $\epure(X)$ and
$\emix(X)$ in this section, are therefore
\begin{align}
 \epure(X)&=\inf_{a\in\mathbb R^3}\|X-R_a\|_\infty,
 \label{eq:pure-defect}\\
 \emix(X)&=\frac12\sup_{\bar\nu=\bar\eta}
 \left|\int_{\Sph}X\,d\nu-\int_{\Sph}X\,d\eta\right|.
 \label{eq:mixed-defect-barycentric}
\end{align}
Here the supremum is over probability measures on $\Sph$.
The equality of barycentres is exactly equality of the represented
density matrices. In particular,
\begin{equation}
 \emix(X)\le\epure(X),
 \label{eq:easy-comparison}
\end{equation}
by \eqref{eq:general-easy-comparison}. Adding a rotation changes neither
defect: it translates the infimum in \eqref{eq:pure-defect}, and its
averages agree on equal-barycentre ensembles.

\begin{remark}[Translation from a preserved shell]
\label{rem:shell-Bloch-dictionary}
For the shell field of Section~\ref{sec:shell}, put $Q_c(r):=cP(r)$.
Equation~\eqref{eq:shell-projective-potential} gives
\begin{equation}
 \psi(r)=\frac2c\Phi(P(r)),\qquad
 B_H(Q_c(r))=\frac c2X_\psi(r)\cdot\boldsymbol\sigma.
 \label{eq:shell-to-Bloch-potential}
\end{equation}
Thus the defects in \eqref{eq:pure-defect}--\eqref{eq:mixed-defect-barycentric}
are those of the normalised field $\widehat B_H$. Equivalently,
\begin{align}
 \epure(X_\psi)
 &=\frac1c\inf_{h\in\Herm_2^0}\sup_{Q\in c\Proj_2}
       \|B_H(Q)+i[h,Q]\|_1,
 \label{eq:ambient-to-pure}\\
 \emix(X_\psi)
 &=\frac1{2c}\sup_{\substack{\alpha,\beta\in\Prob(c\Proj_2)\\K_\alpha=K_\beta}}
       \left\|\int B_H\,d\alpha-\int B_H\,d\beta\right\|_1.
 \label{eq:ambient-to-mixed}
\end{align}
The factor $c$ in the moment matrix therefore cancels when the two
defects are compared as a ratio. The reduced field itself can still
depend on $c$, as the cross-Kerr example below shows.
\end{remark}

\subsection{Even fields and maximally mixed preparations}

A field is \emph{antipodally even} if $X(-r)=X(r)$ for every
$r\in\Sph$. For a compact set $E\subset\mathbb R^3$, write
$\diam E:=\max_{v,w\in E}|v-w|$.

\begin{lemma}[Defects of an even field]
\label{lem:even-defects}
Every continuous even tangent field $X$ on $\Sph$ satisfies
\begin{equation}
 \epure(X)=\|X\|_\infty,\qquad
 \emix(X)=\frac12\diam X(\Sph),\qquad
 \epure(X)\le2\emix(X).
 \label{eq:even-defects}
\end{equation}
No Hamiltonian hypothesis is required.
\end{lemma}

\begin{proof}
For every $a$ and $r$, comparison at $r$ and $-r$ gives
\[
 \max\{|X(r)-a\times r|,|X(r)+a\times r|\}\ge|X(r)|.
\]
Hence the zero rotation is optimal. For any two probability measures,
\[
 \left|\int X\,d\nu-\int X\,d\eta\right|
 =\left|\iint\bigl(X(r)-X(s)\bigr)\,d\nu(r)d\eta(s)\right|
 \le\diam X(\Sph).
\]
Choose $r,r'$ realising this diameter. The two antipodal measures
$\tfrac12(\delta_r+\delta_{-r})$ and
$\tfrac12(\delta_{r'}+\delta_{-r'})$ have barycentre zero and
averaged velocities $X(r)$ and $X(r')$, so the upper bound is attained.

Finally, let $M=\|X\|_\infty>0$, choose a value $v=X(r_0)$ of norm
$M$, and set $s=v/M$. Tangency at $s$ gives $v\cdot X(s)=0$, whence
\[
 \diam X(\Sph)\ge |v-X(s)|
 =\sqrt{M^2+|X(s)|^2}\ge M.
\]
This proves the last inequality. The case $M=0$ is immediate.
\end{proof}

\begin{proposition}[The defect is attained at the maximally mixed state]
\label{prop:maximally-mixed-fibre}
For a continuous even tangent field, an optimal preparation pair is
\begin{equation}
 \nu_r=\frac12(\delta_r+\delta_{-r}),\qquad
 \nu_{r'}=\frac12(\delta_{r'}+\delta_{-r'}),
 \quad |X(r)-X(r')|=\diam X(\Sph).
 \label{eq:maximally-mixed-fibre}
\end{equation}
Both ensembles represent $I_2/2$. Each can be selected by a binary
projective measurement on a qubit purifying that state.
\end{proposition}

\begin{proof}
The preceding proof establishes optimality. Under
\eqref{eq:Bloch-parametrisation}, antipodal points represent orthogonal
pure states and zero barycentre represents $I_2/2$. In a maximally
entangled two-qubit purification, measurement in the conjugate of either
orthonormal basis prepares that basis with probabilities $1/2$.
\end{proof}

Thus no additional measurement ancilla is needed for these optimal
preparations. Under the fixed-weight rule, an even field assigns the
same initial Bloch velocity to a pure state and to its orthogonal state.
The choice of orthogonal basis can nevertheless change that velocity.

\subsection{Gain and loss with fixed or changing weights}

\begin{proposition}[Qubit covariance dynamics with fixed weights]
\label{prop:qubit-covariance-defects}
Let $a,b\in\mathbb R^3$ and $\gamma_0\in\mathbb R$, and put
\[
 H=\frac12a\cdot\boldsymbol\sigma,\qquad
 \Gamma=\gamma_0I_2+\frac12b\cdot\boldsymbol\sigma.
\]
The pure-state covariance field \eqref{eq:covariance-pure-rate} has
Bloch representation
\begin{equation}
 X(r)=a\times r+Y_b(r),\qquad Y_b(r):=(b\cdot r)r-b,
 \label{eq:qubit-covariance-field}
\end{equation}
and its defects are
\begin{equation}
 \epure(X)=|b|,\qquad \emix(X)=\frac{|b|}{2}.
 \label{eq:qubit-covariance-defects}
\end{equation}
For $b\ne0$, the ratio is $2$. For $b=0$, both defects vanish.
\end{proposition}

\begin{proof}
The Pauli identities give
$\Tr(\Gamma P(r))=\gamma_0+(b\cdot r)/2$. Substitution in
\eqref{eq:covariance-pure-rate} gives \eqref{eq:qubit-covariance-field},
with $\gamma_0$ cancelling. Invariance under addition of a rotation reduces
the calculation to the even tangent field $Y_b$.

Suppose $G:=|b|>0$. Direct calculation gives
\[
 |Y_b(r)|^2=G^2-(b\cdot r)^2,\qquad
 \left|Y_b(r)+\frac b2\right|=\frac G2.
\]
The image therefore lies on a sphere of radius $G/2$. It contains the
two values $Y_b(b/G)=0$ and $Y_b(s)=-b$ for any unit vector $s\perp b$.
Consequently $\|Y_b\|_\infty=\diam Y_b(\Sph)=G$, and
Lemma~\ref{lem:even-defects} proves the claim. The case $b=0$ is
immediate.
\end{proof}

For $b\ne0$, put $\widehat b=b/|b|$ and choose $s\in\Sph$ with
$s\perp b$. By Proposition~\ref{prop:maximally-mixed-fibre}, an optimal
pair is
\begin{equation}
 \nu_\parallel=\frac12(\delta_{\widehat b}+\delta_{-\widehat b}),
 \qquad
 \nu_\perp=\frac12(\delta_s+\delta_{-s}).
 \label{eq:covariance-antipodal-preparations}
\end{equation}
Both ensembles initially represent $I_2/2$. At fixed weights, their
averaged residual velocities are $0$ and $-b$: the polar branches are
stationary for $Y_b$, whereas the equatorial branches move together.
The contribution of $a\times r$ averages to zero for both preparations.

In the normalised covariance dynamics, the weights instead evolve by
\eqref{eq:covariance-updated-weights}, with rate
$g(P)=-2\Tr(\Gamma P)$. Their contribution cancels the
preparation-dependent part, so the weighted velocity
$V_{B,g}$ in \eqref{eq:weighted-initial-velocity} depends only on the
barycentre. This is the cancellation established in
Section~\ref{sec:reweighting}. Changing the mixture prescription does
not change the defects of the pure-state field, but it changes which
averaged velocity describes the mixed-state dynamics.

For $b\ne0$, this pure field is not Hamiltonian for the standard
projective symplectic form. Indeed,
\[
 \int_{\Sph}X\,d\omega=\int_{\Sph}Y_b\,d\omega=-\frac23b\ne0,
\]
whereas \eqref{eq:Hamiltonian-field-mean-zero} requires a Hamiltonian
field to have zero spherical mean. Thus attainment of the ratio $2$
here belongs to the larger class of continuous tangent fields.

\subsection{Quadratic potentials and the cross-Kerr example}

Quadratic Bloch potentials give a Hamiltonian comparison in which both
defects can again be computed exactly. Their even symmetry makes the
calculation depend only on the image of the velocity field.

\begin{proposition}[Quadratic sector]
\label{prop:quadratic-sector}
Let $M$ be a real symmetric $3\times3$ matrix and put
$\psi_M(r)=r^{\mathsf T}Mr$. Then
\begin{equation}
 \epure(X_{\psi_M})=\emix(X_{\psi_M})
 =\lambda_{\max}(M)-\lambda_{\min}(M).
 \label{eq:quadratic-values}
\end{equation}
\end{proposition}

\begin{proof}
The field is $X_{\psi_M}(r)=2Mr\times r$, hence is even.
Choose orthonormal eigenvectors $e_i$ with eigenvalues
$\lambda_1\le\lambda_2\le\lambda_3$, write $r=\sum_i r_i e_i$,
and set $p_i=r_i^2$. Then
\[
 |X_{\psi_M}(r)|^2
 =4\left(\sum_i p_i\lambda_i^2-
              \left(\sum_i p_i\lambda_i\right)^2\right).
\]
The variance in parentheses is at most
$(\lambda_3-\lambda_1)^2/4$: subtracting the midpoint of
$[\lambda_1,\lambda_3]$ bounds the second moment by this value, and
the variance cannot exceed that second moment. Equality holds for
$p_1=p_3=1/2$, $p_2=0$. Thus
$\|X_{\psi_M}\|_\infty=\lambda_3-\lambda_1$.
At $r_\pm=(e_1\pm e_3)/\sqrt2$, the field takes opposite values of
that norm, so its image has diameter $2(\lambda_3-\lambda_1)$.
Lemma~\ref{lem:even-defects} proves \eqref{eq:quadratic-values}.
\end{proof}

\begin{remark}[Cross-Kerr calibration]
\label{rem:cross-kerr}
Consider the two-mode Hamiltonian
$H(z)=\lambda|z_1|^2|z_2|^2$, with $\lambda\in\mathbb R$.
It preserves every norm shell. On $S_c$, let $n_j:=|z_j|^2$ for $j=1,2$ and
$e_3:=(0,0,1)$. Remark~\ref{rem:shell-Bloch-dictionary} gives
\[
 n_{1,2}=\frac c2(1\pm r_3),\qquad
 H=\frac{\lambda c^2}{4}(1-r_3^2),\qquad
 \psi_\lambda(r)=\frac{\lambda c}{2}(1-r_3^2).
\]
Consequently
\[
 B_H(Q_c(r))
 =-\frac{\lambda c^2}{2}r_3(e_3\times r)\cdot\boldsymbol\sigma,
 \qquad
 \epure(X_{\psi_\lambda})=\emix(X_{\psi_\lambda})
 =\frac{|\lambda|c}{2}.
\]
For $\lambda\ne0$, the defect ratio is therefore $1$. The same
conclusion holds for every nonconstant quadratic potential that produces
a nonzero field, by Proposition~\ref{prop:quadratic-sector}. These
examples realise equality in \eqref{eq:easy-comparison}. They calibrate
the normalisations and the effect of the shell scale, but do not determine
the largest possible Hamiltonian defect ratio.
\end{remark}

The two examples separate three ingredients of the general theory:
the pure-state field, the mixture rule, and the scale of an ambient
Hamiltonian reduction. The covariance field changes its averaged
mixed-state behaviour when the weights evolve. The cross-Kerr field is
Hamiltonian and uses fixed weights, with both defects proportional to
the preserved shell parameter $c$. Their exact values illustrate
the comparison estimates and identify which dynamical assumptions
enter their interpretation.

\section{Discussion and open problems}
\label{sec:open}

Approximate barycentric closure controls proximity to a single unitary
generator in every fixed finite dimension. The proof identifies two
sources of the comparison constant: the cost of affine reconstruction
and, for a general tangent field, the correction needed to restore
tangency. Hamiltonian structure removes the second contribution.
The finite-time estimate then transports the resulting common generator
along every preparation, while retaining the fixed-weight assumption.

\paragraph{Optimal constants and dimension.}
The optimal Hamiltonian constants $C_{d,\mathsf N}^\star$, defined in
\eqref{eq:CdN}, satisfy
\[
 C_{d,\mathsf N}^\star\le
 A_d=\frac{2d^d}{(d+1)^{d-1}}\sim\frac{2d}{e}.
\]
Proposition~\ref{prop:universal-reconstruction-general} explains why
this growth cannot be improved through a universal scalar
signed-measure representation of the same affine residual. It does not
show that the optimal rigidity constants grow with $d$. It remains
open whether a comparison independent of dimension is possible for the
trace norm, and how the constants depend on the norm when $d\ge3$.
A different approximation procedure could use information specific to
the field rather than the canonical affine projection.

Even in dimension two, reconstruction cost and optimal comparison
constant need not be identified. The examples in
Section~\ref{sec:qubit-framework} give concrete defect ratios, but do not
solve the extremal Hamiltonian problem. An unpublished companion
manuscript~\cite{NicolasQubit} describes a polynomial construction and
a finite computation with explicit error bounds yielding
$C_2^\star>9801/4780>2$. This reported lower bound is independent of
the arguments in the present paper. The upper bound $A_2=8/3$ follows
from Theorem~\ref{thm:general-dimensional-stability} here, and the
exact value remains open.

\paragraph{Beyond Hamiltonian fields.}
The quotient argument gives a finite correction constant
$\kappa_{d,\mathsf N}$ in \eqref{eq:general-tangency-constant}, but no
explicit formula. Bounding it would quantify the extra cost of tangency
for an arbitrary continuous field. In particular, the covariance example
attains ratio $2$ in the even continuous tangent class, although its
nonconstant gradient part is not Hamiltonian. The optimal comparison
over all continuous tangent fields is a separate problem.

\paragraph{Approximate closure with reweighting.}
Theorem~\ref{thm:exact-weighted-closure} characterises exact initial
preparation independence for a pure field together with a multiplicative
weight rate. A quantitative counterpart would have to approximate both
objects. Adding a constant to the weight rate has no effect after
normalisation, so a suitable defect and comparison distance should
respect that freedom. The fixed-weight estimate proved here does not
by itself provide such a result.

\paragraph{Operational limits.}
The trace-norm defect has a direct initial distinguishability
interpretation under the branchwise rule. Its finite-time consequence
is an upper bound, not a lower bound on sustained separation or a
statistical detection cost. Likewise, a closed evolution of quadratic
moments on a norm shell is not a determination of all observable
distributions. Quantitative connections with measurable energy shifts,
decay rates or particular experimental protocols require an additional
model of the preparation and readout. Keeping those assumptions explicit
is part of the stability statement's physical content.

%\section*{Acknowledgements}
%The author thanks Dorje C. Brody for comments on the physical formulation and for drawing attention to the covariance equation studied in Ref.~\cite{BrodyGraefe2012}.

\end{document}